\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,fancyhdr}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{link}{gray}{0}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link]{hyperref}
\hypersetup{pdftitle={Tensor restriction with identical flattening spectra},
pdfauthor={Kevin Cui},pdfsubject={Bounded copy costs and sharp complexity thresholds}}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\mathbb K}
\newcommand{\C}{\mathbb C}

\newcommand{\T}{\mathsf T}
\newcommand{\D}{\mathsf D}
\newcommand{\E}{\mathsf E}
\newcommand{\Rc}{\mathcal R}
\newcommand{\LL}{\mathcal L}

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\ar}{\forall\mathbb R}
\newcommand{\er}{\exists\mathbb R}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\PPt}{\mathsf P}
\newcommand{\pre}{\preceq}
\newcommand{\bits}{\log_2}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\one}{\mathbf 1}

\newtheorem*{opening}{Main theorem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Tensor restriction with identical flattening spectra\par}
\vspace{5pt}
{\large Bounded copy costs and sharp complexity thresholds\par}
\vspace{8pt}
Kevin Cui
\end{center}

\begin{abstract}
We study asymptotic restriction of sparse zero--one tensors that are
direct sums of products of identity matrices on disjoint pairs of
parties. Each matrix dimension is a power of two. Suppose every corresponding flattening has the same singular
values. If the target is asymptotically obtainable at unit rate, a
bounded number of direct copies of the supply suffices at every
tensor power. Yet one copy at any one power forces equivalence by
local coordinate permutations, even for complex border restriction.
The bound depends on the inputs and can be arbitrarily large with
four parties. The proof combines exact weighted covering costs with
a local counting argument for tilted sums of exponents.

We then classify the decision problem for explicit arrays of variable
order. Dimensions at most four per pair within each block force rigidity. Allowing
dimension eight on two designated pairs gives completeness for the
universal theory of the reals, already with four nontrivial pairs
per block. Three admit a polynomial-time test. The hard instances
have at most 256 nonzero entries per block. The comparison is
independent of the base field and agrees with two-error modular
comparison on this family. We also give a constant-gap hardness
result and characterize when the comparison test extends to
general wire graphs.
\end{abstract}
\noindent{\small\textbf{Keywords.} Tensor powers, asymptotic restriction, computational
complexity, real algebraic decision problems, entanglement conversion.\par}
\noindent{\small\textbf{MSC 2020.} 15A69, 68Q17, 14P10, 90C26.\par}

\section{Introduction}

Consider two multipartite tensors, specified by the lists of their
nonzero entries. Can many copies of the first produce the same
number of copies of the second by local linear maps, with a
subexponential number of extra direct copies? Every bipartition
gives a necessary rank inequality. Even complete agreement of the
singular values on every bipartition leaves this question open.
How complicated can the residual comparison be?

We study tensors built from the following data. The parties come in
pairs. A common index selects one of finitely many blocks. Inside
a block the pairs share independent indices, with dimensions powers
of two. Thus a block is just a product of identity matrices and
every array entry is zero or one. Both the number of parties and
the number of blocks may grow. The block decomposition can be
recovered from the nonzero tuples. In particular, the complexity
results do not rely on a compressed description of exponentially
many nonzero entries.

To a block of dimensions $(2^{a_i})_i$ associate the monomial
$X^a$. Let $P$ and $Q$ be the sums of these monomials, with
repetitions, for the supply and target on $d$ pairs. Write $c_N$
for the least number of direct copies of the $N$-th supply power
needed for the $N$-th target power.

\begin{opening}[Theorem~\ref{thm:bounded} and Proposition~\ref{prop:arbitrary}]
If all cut spectra agree then, over every field and for complex
border restriction,
\[
    R^N\le c_N\le C(P,Q)R^N,\qquad
    R=\max_{X\in[1,2]^d}Q(X)/P(X)\ge1.
\]
Moreover, $c_N=1$ at any power forces $P=Q$.
\end{opening}

In particular $\log c_N=o(N)$ implies a bounded number of copies
even when the maps only delete and identify coordinates. No universal
constant suffices even on four parties. Without the common affine
span implied by equal spectra, exponent zero can require
$\Theta(\sqrt N)$ copies.

\paragraph{How hard is the decision?}
Among instances with identical flattening spectra, dimensions
$1,2,4$ within the blocks admit only trivial comparisons, detectable
by comparing two lists. Allow dimension $8$ at just two distinguished
pairs. If each block uses at most three nontrivial pairs, there is
still a polynomial-time algorithm. With four such pairs the
problem is complete for $\ar$, the complement of the existential
theory of the reals. This holds even if the two distinguished pairs
can be exchanged and the tensors become identical by local basis
permutations upon merging the pairs. Here merging two pairs collects
their first endpoints at one party and their second endpoints at
another. These adjacent bounds count active pairs within each block.
The total number of parties is unbounded. Table~\ref{tab:classes}
summarizes the transition.

\begin{table}[ht]
\centering
\caption{Asymptotic comparison at unit rate under equal cut spectra.}\label{tab:classes}
\small
\begin{tabular}{p{2.72in}ccc}
\toprule
Dimension bounds per block&Active pairs&Comparison&Result\\
\midrule
All at most $4$&arbitrary&$\PPt$&Thm.~\ref{thm:eight}\\
Two at most $8$, others at most $4$&$\le3$&$\PPt$&Thm.~\ref{thm:adjacent}\\
Two at most $8$, others at most $4$&$\le4$&$\ar$-complete&Thm.~\ref{thm:adjacent}\\
\bottomrule
\end{tabular}
\end{table}

The result persists for every fixed number $s\ge3$ of distinguished
pairs when we require agreement after merging any two of them.
The critical individual exponent on these pairs is $2(s-1)$,
and the transition is from $s+1$ to $s+2$ active pairs per block
when the remaining exponents are at most two. A separate
total-degree threshold gives $\coNP$-completeness two degrees above
the minimum for a nontrivial comparison. Even a fixed additive gap
in the copy exponent gives an $\NP$-hard distinction. We give
small instances where a positive exponent is doubly exponentially
small as a function of the number of parties.

\paragraph{Mechanism.}
A weighted decomposition over nested and disjoint cuts gives
the lower bound. A filtration of spaces of covectors works even
over finite fields. Its integer version handles the simultaneous
high and low errors of arithmetic tensor comparison. Integration
over the cut weights gives the polynomial quotient. Retaining
the unintegrated inequalities gives one-copy rigidity.

A type decomposition suffices to obtain a polynomial prefactor in
the upper bound. To remove that loss we group words by exponent and
compare individual coefficients using tilted probability laws.
The two local probability factors have the same power of $N$
because the cut identities determine the affine span of the
exponents. A correction by projection onto a normal cone controls
boundary optimizers and bounds how often a supply coefficient is
used (Theorem~\ref{thm:uniform}).

Two further ingredients are needed to obtain the adjacent thresholds.
First, equality of all cut histograms forces a nonnegative difference
of polynomials with just two high-degree variables to factor through
a fixed polynomial in those variables. A coefficient involving both marked variables
recovers the entire quotient. If blocks involve at most three pairs,
this quotient is a sum of univariate quadratics.
Second, a cancellation in a quartic penalty gives a reduction from
real feasibility in which each monomial uses only two variables.
This is what makes \emph{four} active pairs suffice. The reduction
also allows bounded block multiplicities and a planar subcubic
interaction graph away from the distinguished pairs.

\paragraph{Which architectures admit this calculation?}
The cube criterion is itself a structural restriction. If each
block is instead a product of wires on a fixed simple graph, then
the criterion for all inputs under linear restriction holds
exactly for disconnected star forests, counting isolated vertices
as components (Theorem~\ref{thm:forest}). If maps must be
nonnegative, all disconnected forests qualify. A path of length
three and an isolated vertex distinguish the two settings.
The same integer construction separates them over every field.

\paragraph{Local labels.}
The supplement replaces global blocks by overlapping sets of readers.
It gives an explicit reduction from the comparison problem to
containment of rate regions and a counterexample to the converse
without an entropy surplus. For a three-uniform family, the excess
over a candidate support formula is comparable to the fewest
monochromatic edges in a two-colouring. These results concern
factorized inputs. The article's sparse array theorems do not
require this extension.

\subsection*{Relation to previous work}
Strassen's asymptotic spectrum converts asymptotic comparison into
simultaneous scalar inequalities. See Wigderson and Zuiddam
\cite{WZ} for an account of the theory and of type arguments.
Noncrossing functionals and spectral geometry are developed in
\cite{Botero,VZ,Zhou,Euclid}. Over the complex numbers the cube
criterion for the matching family can already be recovered from
the usual spectral comparison, the evaluation on wire products
and noncrossing cuts on a line. For the rational modular setting,
compare the two-error theory in \cite{AT} and the modular tree
functionals in \cite{CuiT}. The basic idea of a box test has a
particularly close predecessor in the labelled-star model of the
companion preprint \cite{CuiS}, which studies higher-order contact
at identical cut spectra and embeds polynomial minimization into
leading rate differences. We do not claim that box comparison or
the general connection to polynomial minimization as new.
For related comparisons of convolution powers under stochastic
domination see Aubrun and Nechita \cite{AN}. Our routing estimate
allows a cost for coordinate deficits and applies at equality
of the optimized exponential rates.

Houlberg \cite[Theorem 2.1]{Houlberg} gives four-party tensors with
the same Schmidt spectra and equivalence after every proper grouping,
but with nontrivial asymptotic conversion losses. That example uses
a stronger grouping condition on four parties. The present problem
asks for a complexity classification as the number of parties grows.
Its hard instances agree on specified mergers and, more strongly
than would follow from a single symmetric evaluation, on a continuum
of rate measurements. Related questions on compatible cut ranks
appear in \cite{CuiP,ZRL}. The exact per-cut integer budget criterion
in Proposition~\ref{prop:cylinder} uses neither inner products nor a
choice of characteristic.

The real-algebraic part uses the bounded feasibility problem of
Abrahamsen, Adamaszek and Miltzow \cite{AAM}. Minimum bounds by
perturbation and multiplication matrices go back at least to
\cite{JP}. For strict inequalities on bounded domains we refer to the
revised \cite[Proposition 2.18]{SS} for low levels of the real
hierarchy. Ganz \cite[Theorem 8.1]{Ganz} obtains a sparse strict
test with three variables per monomial. Nonnegativity of
biquadratic forms is already $\ar$-complete
\cite[Theorem 2.3]{BDJ}. We retain explicit coefficient mass and
monomial support bounds throughout, since the multiplicity of a
block must be paid for in the input length.
\section{The input model and comparison orders}\label{sec:normal}

All tensor products group the factors belonging to each party. For
a nonempty set $I$ of parties and a positive integer $q$ let
\[
     \D_I(q)=\sum_{a=1}^q\bigotimes_{v\in I}e_a
\]
with trivial factors off $I$. Write $\D(q)$ when $I$ is the full
set. A direct sum uses disjoint blocks at every party, so $q$
direct copies of $A$ are $\D(q)A$. For $d\ge2$ fix $2d$ labelled
parties, in pairs $\{i^+,i^-\}$ for $1\le i\le d$. Denote
$\D_{\{i^+,i^-\}}(q)$ by $\E_i(q)$.

For a nonzero polynomial $P\in\N[X_1,\ldots,X_d]$, with $0\in\N$,
write
\begin{equation}\label{eq:normal}
    P(X)=\sum_{b=1}^m X^{a(b)}, \qquad
    \T(P)=\bigoplus_{b=1}^m\ \prod_{i=1}^d \E_i(2^{a_i(b)}).
\end{equation}
Repeated exponents represent separate summands. In particular,
$P(\one)=m$. We always use global sums in \eqref{eq:normal}.
At party $i^\pm$ a coordinate is $(b,u_i)$ with
$1\le u_i\le 2^{a_i(b)}$. An entry is one precisely when all
parties have the same $b$ and both coordinates in each pair agree.
Every other entry is zero. This array makes sense over any field.

The maps $P\mapsto\T(P)$ respect addition and multiplication up to
local coordinate permutations. An exponent bound $E$ means that
$a_i(b)\le E$ for every $i,b$. A total degree bound $J$ means that
$\sum_i a_i(b)\le J$ for every $b$. Thus the dimension used at one
party by a single block is at most $2^E$, while the dimension of
the whole party can be as large as $m2^E$. A block has at most $2^J$
nonzero entries. All tensors in \eqref{eq:normal} have full
single-party flattening rank. Their support is tight in the sense of
Strassen. Assign distinct integers to the local coordinates at $i^+$
and their negatives to the corresponding coordinates at $i^-$. The
sum of the assigned integers is zero throughout the support.

\paragraph{Encoding.}
The input gives the party dimensions and the list of nonzero
coordinates. It need not give the polynomial, block labels or
permutations. The party pairing is fixed by the order of the
dimensions. We permit independent local coordinate permutations.
Our algorithms reject malformed inputs. All hardness reductions
write out every nonzero tuple, with coefficient one, using binary
indices. Complexity is measured in this sparse encoding. In
particular $d$ is part of the input.

\begin{lemma}\label{lem:recognition}
Membership in \eqref{eq:normal} and recovery of $P$ up to the ordering
of its terms take deterministic polynomial time in the sparse input.
For fixed $J$ the reverse construction is polynomial in the length of
the list of terms, including their repetitions.
\end{lemma}
\begin{proof}
Form the incidence hypergraph with vertices the local coordinates
and hyperedges the nonzero tuples. Reject duplicates or unused
coordinates, testing coverage by counting distinct indices against
the encoded dimensions. Check that all indices are in range,
the list is nonempty and every listed value equals one.
Each block is a connected component. In
fact its tuples form a Cartesian product on the pairs, so two tuples
can be connected by changing one pair at a time. There is always
another pair whose coordinates stay fixed. Different blocks share no
coordinate. For each component check that its projection to each
pair is a perfect matching of power-of-two size on the used
coordinates. Check also that the number of tuples is the product of
the matching sizes. These tests force the full Cartesian product.
Relabelling the matchings recovers the normal form. The product of
matching sizes also gives the asserted bound on the reverse
construction.
\end{proof}

\paragraph{Exact restriction.}
For nonzero tensors $A,B$ on the same parties let $c_N(A,B;\K)$ be the
least $K$ for which $B^{\otimes N}$ is a local linear image over
$\K$ of $\D(K) A^{\otimes N}$. Thus $A$ is the supply.
Equivalently the target is a sum of $K$ images of $A^{\otimes N}$
under products of local maps. We write $B\pre_\K A$ if
$\log c_N=o(N)$, and set
\[
       \rho_\K(A,B)=\lim_{N\to\infty}N^{-1}\bits c_N(A,B;\K).
\]
The limit exists by submultiplicativity of the copy counts. A
\emph{coordinate map} sends each input basis vector to zero or to
a single output basis vector, with coefficient one. Distinct input
vectors may have the same image. Define $c_N^{\rm coord}$ by this
restriction on the maps, requiring an exact integer identity.
This convention allows many-to-one maps and differs from monomial
restriction in \cite{CVZ}. Another cost, $c_N^{\rm nn}$, uses local
matrices with nonnegative real entries. It lies between the ordinary
real and the coordinate cost. For the \emph{border} version allow $B^{\otimes N}$ in the complex
Euclidean closure of the attainable images with that many copies.

\paragraph{Two-error modular comparison.}
For integral tensors, write $B\pre_{\rm mod}A$ if for every
$\epsilon>0$ and every positive integer $c$, for all large $N$ there
is an image $Z_N$ of at most $2^{\epsilon N}$ copies of
$A^{\otimes N}$ satisfying
\[
 B^{\otimes N}=Z_N+G_N+L_N,\qquad
 (G_N)_i\in2^{cN}\Z,\qquad \abs{(L_N)_i}\le2^{-cN}.
\]
The local maps have dyadic entries of magnitude and denominator at
most $2^{bN}$ for some $b$ independent of $N$, allowed to depend on
the tensors, $\epsilon$ and $c$. This is the two-error convention
of \cite{AT}. In counting the cost with this convention one can
replace $\epsilon$ by $\rho+\epsilon$ and take the infimum over
$\rho\ge0$. We denote this infimum by $\rho_{\rm mod}$.

\paragraph{The decision classes.}
The class $\er$ consists of languages polynomial-time many-one
reducible to the existential theory of the reals with binary
integer constants. Its complement class is denoted by $\ar$.
The reductions below are deterministic polynomial-time many-one
reductions. For a promised distinction we specify which side is
mapped to each alternative. The precise input restrictions in the
theorems can also be checked in polynomial time.
\section{A field-independent inequality for laminar covers}\label{sec:laminar}
For local spaces $V_v$, write $V_S=\bigotimes_{v\in S}V_v$.
A family $\LL$ of nonempty proper subsets of the parties is laminar
if any two members are disjoint or one contains the other.
A cover of $T$ of dimensions $b_S$ is a family of subspaces
$W_S\subseteq V_S$ of dimensions at most $b_S$ with
\begin{equation}\label{eq:cover}
                  T\in\sum_{S\in\LL} W_S\otimes V_{S^c}.
\end{equation}
All vector spaces in this section are finite dimensional.

\begin{lemma}[Weighted laminar bound]\label{lem:laminar}
Fix local bases over an arbitrary field. Assign integer weights
to their vectors such that the total weight of every support tuple
of $T$ is zero. Let $\mu$ be a probability distribution on this
support. Write $p_S$ for the largest probability of any one value
of the sum of the local weights on $S$. Every cover
\eqref{eq:cover} satisfies
\begin{equation}\label{eq:weighted}
                       \sum_{S\in\LL} b_S p_S\ge1 .
\end{equation}
The same conclusion holds if $T$ is in the complex Euclidean closure
of the tensors admitting such covers.
\end{lemma}
\begin{proof}
Use a rooted inclusion tree, adjoining the full party set as root.
Build subspaces of covectors from the bottom up. Let $F_S$ be the
product of the spaces $U_C$ retained on the maximal proper children
and the full duals on the remaining parties in $S$.
Put $U_S=F_S\cap W_S^\perp$. Then
\begin{equation}\label{eq:flag}
 U_S\subseteq F_S,\qquad
 \dim F_S-\dim U_S\le b_S,\qquad U_{\rm root}(T)=0 .
\end{equation}
Here $U_{\rm root}=F_{\rm root}$ and there is no loss at the root.
Every root test annihilates all terms in \eqref{eq:cover}. For a
convergent sequence of covered complex tensors, choose a subsequence
with fixed dimensions at every node. Compactness of the complex
Grassmannians gives limiting spaces satisfying \eqref{eq:flag}.
In particular the sum of the original covering spaces need not
keep its dimension in the limit.

Give each dual basis element the weight of its matching primal
basis element. For a subspace $U$ let $\mathrm{in}(U)$ be the span
of the lowest-weight components of its nonzero elements. The
weight filtration gives $\dim\mathrm{in}(U)=\dim U$. In a basis
adapted to the filtration the leading components are independent.
Inclusion is preserved, and
\[
         \mathrm{in}(U\otimes V)
             =\mathrm{in}(U)\otimes\mathrm{in}(V)
\]
by the product of leading components and equality of dimensions.
Replace all spaces in \eqref{eq:flag} by their initial spaces.
Root annihilation is preserved. Indeed evaluation on $T$ reads
only the weight-zero component, and a lowest component is either
that component or has weight different from zero.

All spaces are now graded. For each $S$ at most $b_S$ weight values
lose any dimension in passing from $F_S$ to $U_S$. If the left-hand
side of \eqref{eq:weighted} were less than one, some support tuple
would avoid all the lost weight values. Its coordinate test belongs
to $U_S$ at every node by induction. At the root this test evaluates
to a nonzero entry of $T$, contradicting \eqref{eq:flag}.
\end{proof}

\begin{corollary}[Products of labels]\label{cor:product}
For $T=\prod_j\D_{I_j}(q_j)$ let
$R_S=\prod_{j:I_j\text{ crosses } S}q_j$ be its flattening rank
on $S$. In \eqref{eq:cover}, including complex closure,
\[
                          \sum_{S\in\LL}b_S/R_S\ge1 .
\]
\end{corollary}
\begin{proof}
Choose the labels independently and uniformly. For each label
$j$ and each of its values, assign an integer weight at each
participating party, summing to zero across these parties. Add the
contributions at each local coordinate. The sum on $S$ depends only
on crossing labels. Choose the weights so that all distinct crossing
strings give distinct sums, simultaneously for every $S$.
For two strings differing at a crossing label, the forbidden
equality is a proper linear equation. Move one unit of the weight
of the differing value from one side to the other. Finitely many
proper rational hyperplanes cannot cover the integer lattice of
free weights. These weights grade basis vectors by integers even
in positive characteristic. Now $p_S=1/R_S$ and the lemma applies.
\end{proof}

\begin{proposition}[Exact cut budgets]\label{prop:cylinder}
For a product of labels, let $\Omega=\prod_j[q_j]$ be the set of
consistent assignments. For a cut $S$ let $\pi_S$ record the
values of the crossing labels. A cover with budgets $b_S$ exists
if and only if there are sets $A_S$ of crossing strings with
\[
      |A_S|\le b_S,\qquad
      \Omega=\bigcup_{S\in\LL}\pi_S^{-1}(A_S).
\]
When it exists, one can decompose the target over the integers
into disjoint zero--one rectangles, with at most $b_S$ rectangles
of rank one across each cut $S$. The same criterion holds for
complex closure.
\end{proposition}
\begin{proof}
The proof of Lemma~\ref{lem:laminar} shows that the lost weight
values must hit every consistent assignment. For the weights of
Corollary~\ref{cor:product} these values identify crossing strings.
Conversely, order the cuts and assign a tuple to the first cut
hitting it. For a fixed crossing string at $S$, the remaining
labels are internal to $S$ or to its complement. Each earlier
non-hit condition depends on the fixed string and labels on just
one of the sides, since an earlier cut is contained in $S$, contains
$S$, or is disjoint from $S$. The surviving tuples at this string
therefore form a rectangle across $S$, possibly empty. Summing
the resulting disjoint rectangles gives the claimed decomposition.
\end{proof}

For instance the bound of Corollary~\ref{cor:product} cannot detect
the infeasibility of budgets $1,1$ on $\{a\},\{c\}$ for the product
$\D_{\{a,b\}}(2)\D_{\{c,d\}}(2)$. One row and one column cannot
cover a two-by-two array. Proposition~\ref{prop:cylinder} does detect it.

The initial-space argument is related to the antichain method for
slice rank \cite[Proposition 4]{TS}. Over $\C$, the normalized
bound for compatible cuts follows also by successive orthogonal
projections \cite{CuiP,ZRL}. The general product problem with
restrictions on the allowed cuts is studied in \cite{Peng}.
Proposition~\ref{prop:cylinder} concerns the whole vector of
budgets for a laminar family.

\subsection{Weighted costs of global sums}

Fix a nonempty laminar family of $h$ cuts. For $t_S>0$, the
weighted cover cost $M_t(T)$ is the minimum of $\sum_S t_S b_S$
over covers of $T$. It cannot increase under local maps, and it
is subadditive under addition. We need an exact evaluation on a
particular family of sums.

\begin{proposition}\label{prop:mincut}
Let $T=\bigoplus_j T_j$ be a global direct sum of products of
labels. For $r_{jS}=\rk_S T_j$,
\begin{equation}\label{eq:mins}
                 M_t(T)=\sum_j\min_S t_S r_{jS} .
\end{equation}
The formula holds over every field, including for the corresponding
complex closure cost obtained by allowing limits of covers with fixed
budgets.
\end{proposition}
\begin{proof}
Assign each block to its cheapest cut and use its rank decomposition.
For the converse write $m_j=\min_S t_S r_{jS}$ and $M=\sum_jm_j$.
Choose block $j$ with probability $m_j/M$, then choose its labels
independently and uniformly. Use the weights of
Corollary~\ref{cor:product} with an additional global label
for the block and separate weight variables for each block's own
labels. Since each cut sees the block, the same avoidance of
finitely many hyperplanes makes the weight on $S$ distinguish
the block and its entire crossing string. Every attained weight has
probability
\[
                     \frac{m_j}{M r_{jS}}\le\frac{t_S}{M}.
\]
Apply Lemma~\ref{lem:laminar}.
\end{proof}

There is a useful integral form of this result. Index the cuts by
$1,\ldots,h$. For $\alpha_i>0$ with $\sum_i\alpha_i=1$ and
$r_i>0$, set $t_1=1$. Then
\begin{equation}\label{eq:integral}
 \alpha_1\int_{(0,\infty)^{h-1}}\min_i(t_i r_i)
       \prod_{i=2}^h\alpha_i t_i^{-1-\alpha_i}\,\mathrm dt_i
     =\prod_i r_i^{\alpha_i}.
\end{equation}
Indeed integrate the indicator that the minimum exceeds $u$ and
use Tonelli's theorem. The left-hand side becomes
$\alpha_1\int_0^{r_1}\prod_{i=2}^h(r_i/u)^{\alpha_i}\,\mathrm du$.
For $h=1$ the identity is immediate. In particular, inequalities
between the costs \eqref{eq:mins} imply the corresponding inequalities
for sums of weighted geometric means. Equality of the latter under
pointwise domination forces equality of the costs for every $t>0$
by continuity, positive density and homogeneity.

\subsection{Integral tests for the modular order}
\begin{lemma}[Integral tests for two errors]\label{lem:mod}
Keep the party set and the nonempty laminar family fixed. Let
$h=|\LL|$. Let $T_N$ be a nonzero zero--one tensor with product of local
dimensions at most $D^N$, $D\ge2$. Give it weights and a distribution
with largest atom probabilities $p_S$ as in Lemma~\ref{lem:laminar}. Suppose $T_N=Z_N+G_N+L_N$
with the two errors in Section~\ref{sec:normal}, for integer
$c>2+h\bits D$. Assume
\begin{equation}\label{eq:intdecomp}
 2^{B_N}Z_N=\sum_{S\in\LL}\sum_{j=1}^{b_S} u_{Sj}\otimes v_{Sj},
 \qquad u_{Sj},v_{Sj}\text{ integral on } S,S^c,\quad 0\le B_N\le bN ,
\end{equation}
with $B_N$ an integer. Then for $N\ge h$,
\[
                     1\le 2h(b+c)\sum_S b_S p_S.
\]
No bound on the magnitudes of the integral factors in
\eqref{eq:intdecomp} is needed.
\end{lemma}
\begin{proof}
Use the inclusion tree of Lemma~\ref{lem:laminar} over $\Q$.
Set $M=2^{\lfloor N/h\rfloor}$. At node $S$ start with the
integer product basis of $F_S$ formed from earlier bases and
coordinate rows. Evaluate its combinations with coefficients
in $\{0,\ldots,M-1\}$ on the $b_S$ vectors $u_{Sj}$ modulo
$2^{B_N+cN}$. There are at most $2^{(B_N+cN)b_S}$ lists.
Take differences from a representative of a largest fibre and
choose a maximal independent subset as a basis of $U_S$.
A $k$-dimensional affine space contains at most $M^k$ points of
this grid by projection onto independent coordinates. Hence
\[
            \dim F_S-\dim U_S\le
            (B_N+cN)b_S/\lfloor N/h\rfloor\le2h(b+c)b_S.
\]

The root product basis evaluates on $2^{B_N}Z_N$ to multiples
of $2^{B_N+cN}$. Indeed the expansion back to each earlier node
uses integer coefficients, and the complementary factors in
\eqref{eq:intdecomp} are integral. Each basis row has $\ell^1$
norm at most $(M D^N)^h$ at the root because at each step the product
of the child bounds is multiplied by at most $M D^N$.
Consequently the low error evaluates to less than one and the
target to an integer of magnitude less than $2^{cN}$. Since the
image and high error evaluate to multiples of $2^{cN}$, every
root basis row annihilates the target. Only now pass to the
rational spans. The initial-space proof of Lemma~\ref{lem:laminar}
applied to these flags now gives the bound.
\end{proof}
\section{The exact copy exponent}\label{sec:cost}

Put
\[
     R(P,Q)=\max_{X\in[1,2]^d}\frac{Q(X)}{P(X)},\qquad
     R_+(P,Q)=\max\{1,R(P,Q)\}.
\]
The ratio is oriented from supply $P$ to demand $Q$.

\begin{theorem}[Finite-copy comparison]\label{thm:cost}
For nonzero $P,Q$ as in \eqref{eq:normal}, there is a constant
$C=C(P,Q)$ such that for all $N\ge1$ and every field $\K$,
\begin{equation}\label{eq:cost}
 R_+(P,Q)^N
 \le c_N(\T(P),\T(Q);\K)
 \le c_N^{\rm coord}(\T(P),\T(Q))
 \le (N+1)^C R_+(P,Q)^N .
\end{equation}
The lower bound holds also for complex border restriction.
All these exponents and $\rho_{\rm mod}$ equal $\bits R_+(P,Q)$.
Thus for every comparison in Section~\ref{sec:normal} we have
\begin{equation}\label{eq:cube}
                   \T(Q)\pre\T(P)
 \quad\Longleftrightarrow\quad P(X)\ge Q(X)\quad(X\in[1,2]^d).
\end{equation}
\end{theorem}

\subsection{Type tensors and the lower bound}
Write $m_P=P(\one)$ and $\bar a(p)=\sum_b p_b a(b)$ for a
distribution on the $m_P$ letters of the supply. A type is such a
distribution with integral $Np_b$. Grouping words of a common type
and sorting the wires of each word gives, by local coordinate
permutations, the block
\[
     B_P(p)=\D(M_N(p))\prod_{i=1}^d\E_i(2^{N\bar a_i(p)}),
       \qquad M_N(p)=\binom{N}{(Np_b)_b}.
\]
The decomposition is an actual direct sum and has at most
$(N+1)^{m_P}$ blocks. Use $\bar b(q)$ for the corresponding mean
exponent of a target type.

For the lower bound take a successful comparison with $K$ copies.
Fix $x\in[0,1]^d$. Place the parties of pair one at $0,x_1$,
those of pair two at $1-x_2,1$, and each remaining pair at
$0,x_i$. The positive gaps between consecutive distinct positions
determine prefix cuts $S$ with lengths $\ell_S$ summing to one.
For any product of labels define
$w_x(B)=\prod_S\rk_S(B)^{\ell_S}$. An index on the whole set
contributes its dimension, and a pair index of size $q$ contributes
$q^{x_i}$. Consequently
\begin{equation}\label{eq:typeidentity}
      \sum_p w_x(B_P(p))
       =\sum_p M_N(p)2^{N x\cdot\bar a(p)}
       =P(2^{x_1},\ldots,2^{x_d})^N .
\end{equation}

For an exact image, by
Proposition~\ref{prop:mincut} and monotonicity, for every $t>0$,
\[
    M_t(\T(Q)^{\otimes N})\le K M_t(\T(P)^{\otimes N}).
\]
The same holds in complex closure. Indeed the supply has a fixed
minimizing cover, whose individual budgets still apply to every
image before taking a limit. Integrate with weights $\alpha_S=\ell_S$
in \eqref{eq:integral} and use \eqref{eq:typeidentity}. This gives
$Q(2^x)^N\le K P(2^x)^N$ without a type-count loss. Maximizing
over $x$ and using $K\ge1$ proves the lower bound.

For modular comparison use $c>2+(2d-1)\bits D$, where $D$
bounds the product of the target party dimensions per copy. Choose
this error parameter before bounding the denominators. Assign each
supply type to its cheapest cut for $t$. Fixing the crossing labels
gives an integral rank decomposition across that cut. At each
party clear all dyadic denominators by a single power of two,
uniformly over the $K$ direct copies. Their exponents sum over
parties to $B_N\le bN$ for fixed $b$. Applying these scaled maps
to the rectangles gives \eqref{eq:intdecomp} with
$\sum_S t_S b_S=K M_t(\T(P)^{\otimes N})$. Use the distribution
from Proposition~\ref{prop:mincut} on the target, so
$p_S\le t_S/M_t(\T(Q)^{\otimes N})$. Lemma~\ref{lem:mod} gives
\[
    M_t(\T(Q)^{\otimes N})
           \le 2(2d-1)(b+c) K M_t(\T(P)^{\otimes N})
\]
for $N\ge2d-1$. Integration gives the same lower bound on the
exponent as before. The argument also permits unbounded dyadic
numerators.

\subsection{An integer construction}
Throughout this proof $H$ denotes entropy in bits. Fix one target
type $q$, set $b=\bar b(q)$, and minimize over the cube
\[
          \bits P(2^x)-x\cdot b-H(q).
\]
Let $x_*$ minimize this function and let $p$ be the probability
distribution proportional to $2^{x_*\cdot a(j)}$ on supply letters.
The gradient is $\bar a(p)-b$. The first-order inequality on the
cube says that $x_*$ minimizes the linear function with this gradient.
By the entropy identity at $p$ and the entropy inequality at $q$,
\begin{align}
 H(p)-H(q)-\sum_i(b_i-\bar a_i(p))_+
  &=\bits P(2^{x_*})-x_*\cdot b-H(q) \notag\\
  &\ge \bits P(2^{x_*})-\bits Q(2^{x_*})
       \ge-\bits R(P,Q).                         \label{eq:payment}
\end{align}
Here $(u)_+=\max\{u,0\}$. The minimum of a linear function over
the cube is the sum of its negative coefficients.

Round $p$ to a type $p'$ with coordinate errors at most $1/N$ by
rounding down and distributing the shortfall to the largest
remainders. Then $N(\bar a(p')-\bar a(p))=O_P(1)$ and
$N(H(p')-H(p))=O_P(\log(N+1))$, by the modulus of continuity of
$-t\log t$ on $[0,1]$. Integral comparison of $\log(N!)$ gives
$\bits M_N(p')=NH(p')+O_P(\log(N+1))$, uniformly in the type.

The block $B_P(p')$ in $K_q$ global copies contains a shared index
of size $K_q M_N(p')$. It suffices that
\begin{equation}\label{eq:payment2}
       K_q M_N(p')\ge M_N(q)\prod_i 2^{N(b_i-\bar a_i(p'))_+}.
\end{equation}
Truncate this index to the right-hand side and split it into the
output index and one index for each deficient pair. Delete the
unneeded readers of each latter index by sending its basis vectors
to the scalar one. Truncate surplus pair dimensions and permute
local bases. This realizes the target type with coordinate maps.
Every output term has exactly one surviving input tuple. In
particular the construction works as an integer identity.

Choose $K_q$ by rounding the required ratio in \eqref{eq:payment2}
up to an integer. Inequality \eqref{eq:payment} bounds it by
$(N+1)^{O_{P,Q}(1)}R_+(P,Q)^N$. Allocate disjoint copies to distinct
target types and embed their images in the designated output blocks.
The number of target types is polynomial in $N$. This proves the
upper bound and finishes Theorem~\ref{thm:cost}. \hfill$\square$

\begin{corollary}[Simultaneous label demands]\label{cor:region}
Allow a global output label and one private label for each pair,
with nonnegative rates $r_0,r_1,\ldots,r_d$ in bits per copy. For
each $N$ round the dimensions $2^{Nr_i}$ up to integers. The region
attainable from $\T(P)^{\otimes N}$ with subexponential copy overhead
is the same in all the comparisons above and equals
\begin{equation}\label{eq:region}
   \Rc(P)=\left\{(r_0,r)\ge0:
   r_0+x\cdot r\le\bits P(2^x)\ \text{for every }x\in[0,1]^d\right\}.
\end{equation}
Each right-hand side is the support value in its indicated direction.
The upper construction requires at most polynomially many copies.
\end{corollary}
\begin{proof}
The lower bound proof uses a single target product of labels.
For the upper bound replace $H(q),b$ in \eqref{eq:payment} by
$r_0,r$ and replace $M_N(q)$ by $\lceil2^{Nr_0}\rceil$. Rounding
the pair dimensions up increases each payment by at most one bit,
using a ceiling on the ratio when a wire is deficient. Truncate the
resulting wire to exactly $\lceil2^{Nr_i}\rceil$ coordinates.
For fixed $x$, the distribution $p_j=2^{x\cdot a(j)}/P(2^x)$
gives feasible rates $(H(p),\bar a(p))$ attaining equality at $x$,
by the entropy formula. The same type rounding gives these rates
with polynomially many copies.
\end{proof}
\section{When the prefactor is bounded}\label{sec:uniform}

The polynomial in Theorem~\ref{thm:cost} pays separately for all
target types. A more economical allocation is possible when the
two exponent sets span the same affine space.

\begin{theorem}[Uniform copy bound]\label{thm:uniform}
Suppose the exponent sets of $P$ and $Q$ have the same affine span.
For some $C=C(P,Q)$ and every $N\ge1$,
\begin{equation}\label{eq:uniform}
             c_N^{\rm coord}(\T(P),\T(Q))
                    \le \big\lceil C R(P,Q)^N\big\rceil .
\end{equation}
\end{theorem}

In particular $P\ge Q$ on the cube now suffices for a bounded
number of direct copies at \emph{every} power. Strict inequality
everywhere eventually suffices for a single copy. In
Section~\ref{sec:blind} we show that identical flattening spectra
imply the affine hypothesis and preclude a single copy at any
power unless the two polynomials agree.

For a list $U=\sum_{j=1}^m X^{a(j)}$ write
\[
 f_U(x)=\bits U(2^x),\quad
 \pi_j(x)=2^{x\cdot a(j)-f_U(x)},\quad
 p_U(x)=\nabla f_U(x)=\sum_j\pi_j(x)a(j).
\]
Let $A$ be the affine span of the list, $L=A-A$ and $r=\dim L$.
Under $N$ independent draws with law $\pi(x)$, the probability
that the sum of exponents equals $a$ is
\[
      \nu_{U,x,N}(a)=([X^a]U^N)\,2^{x\cdot a-N f_U(x)} .
\]
Constants below are positive and may depend on the fixed lists.

\begin{lemma}[Local counting estimates]\label{lem:localcounts}
Uniformly for $x\in[0,1]^d$ and $N\ge1$,
\begin{equation}\label{eq:atomup}
 \nu_{U,x,N}(a)\le C N^{-r/2}
           \exp\big(-cN\|a/N-p_U(x)\|^2\big) .
\end{equation}
There is an $\eta>0$ such that each $z\in A$ with
$\|z-p_U(x)\|\le\eta$ has an exponent $a$ with
\begin{equation}\label{eq:atomdown}
    \|a-Nz\|\le C,\qquad
    \nu_{U,x,N}(a)\ge c N^{-r/2}
           \exp\big(-CN\|z-p_U(x)\|^2\big).
\end{equation}
\end{lemma}

\begin{proof}
The case $r=0$ is immediate. On a fixed compact set of tilts
every letter has probability bounded below. Choose $r+1$ affinely
independent letters. Conditional on all draws outside this sublist
and on their positions, the sum determines the counts of the
remaining letters. Except with exponentially small probability at
least $cN$ draws remain, by a binomial tail estimate. For $k$ such
draws the maximum multinomial atom is $O(k^{-r/2})$ uniformly.
If every count is at least half its mean, use Stirling's inequalities
and nonnegativity of relative entropy. Otherwise a binomial tail
gives a stronger bound. Thus every atom is $O(N^{-r/2})$.

For an attainable sum put $h=a/N-p_U(x)$. Apply this estimate at
$x'=x+\epsilon h$ for a small fixed $\epsilon>0$. These tilts lie
in a common compact set. The ratio of the probabilities at $x$
and $x'$ is
\[
  2^{N(f_U(x')-f_U(x)-(x'-x)\cdot(a/N))}
          \le 2^{N(-\epsilon+C\epsilon^2)\|h\|^2}
\]
by the bounded Hessian. This proves \eqref{eq:atomup}.

Choose a linear right inverse on $L$ of $w\mapsto\sum_jw_ja(j)$
restricted to $\sum_jw_j=0$. Adding its value at $z-p_U(x)$ to
$\pi(x)$ gives a probability vector $\pi'$ with mean $z$ and entries
uniformly bounded away from zero for small enough $\eta$.
Round $N\pi'$ to counts of sum $N$, within one per entry. Their
exponent $a$ has the asserted distance bound.

The matrix with columns $(1,a(j))$ has $m-1-r$ independent
integer vectors spanning its real kernel. Add all their linear
combinations with integer coefficients between $0$ and
$\lfloor\sqrt N\rfloor$ to the rounded counts. For large $N$
the resulting types $\sigma$ stay in a fixed compact subset of
the open probability simplex and give the same exponent $a$.
In natural logarithms,
\[
   D_{\rm KL}(\sigma\|\pi(x))
       \le\sum_j\frac{(\sigma_j-\pi_j(x))^2}{\pi_j(x)}
       \le C\big(\|z-p_U(x)\|^2+1/N\big).
\]
Stirling's lower bound for the probability of each such type is
$cN^{-(m-1)/2}\exp(-N D_{\rm KL}(\sigma\|\pi(x)))$.
Summing over at least $N^{(m-1-r)/2}$ types proves
\eqref{eq:atomdown}. For the finitely many small $N$ the rounded
type alone suffices after changing constants.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
For a target exponent $b$ with $q_N(b)=[X^b]Q^N>0$ put $y=b/N$.
Choose $x$ minimizing $f_P(x)-x\cdot y$ on the cube $B=[0,1]^d$.
Use the common $A,L,r$ of the two lists. Set
\[
  p=p_P(x),\quad q=p_Q(x),\quad
  K=L\cap\{w:w\cdot(x'-x)\le0\ \text{for all }x'\in B\}.
\]
By optimality, $v=y-p\in K$. Let $\delta$ be the Euclidean
projection of $q-p$ onto this closed convex cone.
For a fixed $0<\tau<1$ to be chosen put
\begin{equation}\label{eq:routing}
        z=p+\tau(v-\delta).
\end{equation}
Projection is nonexpansive and fixes $v$, so
$\|z-p\|\le\tau\|y-q\|$. Moreover
$y-z=(1-\tau)v+\tau\delta\in K$.
This makes the cost of the deficient coordinates linear at the
selected price. Simply interpolating between $p$ and $y$ would lose
the first estimate at a boundary optimizer.

Choose $\tau$ sufficiently small for \eqref{eq:atomdown} to give
an exponent $a$ for $P$ near $Nz$, uniformly in $y,x$.
Put $h(w)=\sum_i(w_i)_+=\max_{x'\in B}x'\cdot w$.
Since $h(N(y-z))=x\cdot N(y-z)$ and $\|a-Nz\|=O(1)$,
\[
          0\le h(b-a)-x\cdot(b-a)\le\|a-Nz\|_1=O(1).
\]
Writing $p_N(a)=[X^a]P^N$, the two counting estimates give
\[
 \frac{2^{h(b-a)}q_N(b)}{p_N(a)}
     \le C\, R(P,Q)^N
           \exp\big((C'\tau^2-c)N\|y-q\|^2\big).
\]
Decrease $\tau$ once so that $C'\tau^2<c$.

We must still bound the number of times each source exponent is
charged. Group the chosen prices by the relative interiors of
faces of $B$. In each group the cone $K$ is fixed. Compare two
choices, denoting the second by primes. Since $x-x'$ is orthogonal
to $K$,
\[
 (x-x')\cdot(z-z')=(x-x')\cdot(p-p')
                  \ge c\|\operatorname{proj}_L(x-x')\|^2.
\]
Indeed the Hessian of $f_P$ is $\ln 2$ times the covariance of the
exponent law, uniformly positive definite on $L$ by compactness
when $r>0$. For $r=0$ both sides vanish. As $z-z'\in L$, this
bounds $\|\operatorname{proj}_L(x-x')\|$ by $C\|z-z'\|$. Both
means depend only on the projection of $x$ onto $L$, with bounded
derivatives. Projection onto the fixed cone is nonexpansive.
Recovering $y=z/\tau+(1-1/\tau)p+\delta$ gives
$\|y-y'\|\le C_\tau\|z-z'\|$.

Thus all target exponents assigned to the same $a$ within one
group lie in an integer ball of bounded radius. There are only
finitely many faces. Summing the ratio bound over these targets
costs only a constant factor. For each target word of exponent $b$
reserve $2^{h(b-a)}$ distinct source words of exponent $a$ across
the indicated copies. Split their common index to supply the
deficient wires and truncate the others as in \eqref{eq:payment2}.
Distinct reservations are disjoint at every party, proving the bound.
\end{proof}
\section{What the flattenings and mergers determine}\label{sec:blind}

Throughout this section let $F=P-Q$. We compare the singular
values over $\C$ of each corresponding flattening of the original
zero--one arrays, including multiplicities and zero values. We call
this condition \emph{equal cut spectra}. We require the same local
dimensions. Equivalently one may compare the spectra of the
unnormalized reduced density matrices.

\begin{lemma}[Cut identities]\label{lem:cuts}
The tensors $\T(P),\T(Q)$ have equal cut spectra if and only if
\begin{equation}\label{eq:cuts}
             F(Z_1,\ldots,Z_d)=0
    \quad\text{in }\Z[T]\quad\text{for all }Z_i\in\{2,T\}.
\end{equation}
\end{lemma}
\begin{proof}
Write $S$ for the pairs split by a nontrivial cut. A block of
exponent vector $a$ contributes $2^{\sum_{i\in S}a_i}$ nonzero
squared singular values, all equal to $2^{\sum_{i\notin S}a_i}$.
This follows by writing each split wire as an identity and each
unsplit wire as a vector of squared norm its dimension. Both sides
read the block, so the histograms add. Recording a squared value
$2^h$ as $T^h$ gives precisely the substitution in \eqref{eq:cuts}.
Every $S$ occurs, including the empty set since $d\ge2$. The rank
of the singleton cut equals the corresponding local dimension.
Thus agreement also fixes the shape of every flattening and all
zero multiplicities.
\end{proof}

For a fixed total degree bound $J$ one need only examine subsets
$S$ of size at most $J$. Indeed replacing $Z_i$ by $T+(2-T)b_i$,
$b_i\in\{0,1\}$, gives multilinear degree at most $J$ in the
Boolean variables after reducing $b_i^2=b_i$. Its coefficients
over $\Z[T]$ are recovered by inclusion--exclusion on these subsets.
Even without a fixed degree bound there is a polynomial-time check
in the sparse array encoding. For each block expand
$\prod_{i:a_i>0}(T^{a_i}+(2^{a_i}-T^{a_i})b_i)$ and collect
coefficients by Boolean support. The number of supports for that
block is at most $2^{\sum_i a_i}$, its number of listed entries.
The polynomial degrees are at most the logarithm of the block size,
and the coefficient bit lengths are polynomial in the input length.

\subsection{A dichotomy at all finite powers}

\begin{theorem}[Bounded copies and one-copy rigidity]\label{thm:bounded}
Suppose $\T(P),\T(Q)$ have equal cut spectra. Then $R=R(P,Q)\ge1$.
For any field, and also for the complex border cost, the copy counts
from $\T(P)$ to $\T(Q)$ satisfy
\[
     R^N\le c_N\le c_N^{\rm coord}\le C(P,Q)R^N\quad(N\ge1).
\]
If $P\ne Q$ then $c_N\ge2$ for every $N\ge1$. In particular
unit-rate asymptotic comparison is equivalent to a bounded number
of exact direct copies, but a single copy at even one finite power
would force equivalence by local coordinate permutations.
\end{theorem}
\begin{proof}
We have $P(\one)=Q(\one)$, so $R\ge1$. In the notation of
Section~\ref{sec:uniform}, \eqref{eq:cuts} makes $f_P$ and $f_Q$
equal along each line $\one+t\one_S$, where $\one_S$ is a
zero--one indicator. First and second derivatives for singletons
and pairs determine the entire gradient and Hessian at $\one$.
Hence the two tilted exponent laws have the same mean and covariance.
For a law giving every letter positive mass, the range of the
covariance is the direction space of its affine span. The means
then show the affine spans coincide. Apply Theorems~\ref{thm:cost}
and \ref{thm:uniform}, absorbing rounding into $C(P,Q)$.

We prove the one-copy assertion under the weaker assumption
$P(u,\ldots,u)=Q(u,\ldots,u)$ at one $1<u<2^{1/d}$. Equal spectra
give this identity for all $u$. Use the laminar family
\[
          S_0=\{1^+,1^-\},\qquad S_i=\{i^+\}\quad(1\le i\le d).
\]
For a word of exponent $a$ the ranks are $(1,2^{a_1},\ldots,2^{a_d})$.
Take the geometric weights $\alpha_i=\bits u$ for $i\ge1$ and
$\alpha_0=1-d\bits u>0$. A single successful copy at length $N$
orders the costs \eqref{eq:mins}. Their integrals are equal,
being $P(u,\ldots,u)^N$ and $Q(u,\ldots,u)^N$. By the equality
case after \eqref{eq:integral} the costs coincide for every $t>0$.

For arbitrary integer thresholds $k_i$, put
$t_i=(3/2)2^{-k_i}$ for $i\ge1$. The right derivative in $t_0$
at $t_0=1$ of the cost counts exactly the words with $a_i\ge k_i$
for all $i$. Taking successive finite differences recovers every
coefficient. Thus $P^N=Q^N$, hence $P=Q$ by evaluation at positive
points. This proof concerns exact and complex border images.
The modular conclusion at unit rate follows from
Theorem~\ref{thm:cost} and the exact upper bound.
\end{proof}

The coefficient bound in \eqref{eq:uniform} can fail when the
two affine spans differ. Let $P=X^2+Y^2$ and $Q=2XY$. Then
$R=1$. Assign price one to each of the two positive singleton cuts
and put
\[
 W_N=\sum_{k=0}^N\binom Nk 2^{-|2k-N|}.
\]
The costs \eqref{eq:mins} at length $N$ are $2^N W_N$ and $4^N$.
In fact
\begin{equation}\label{eq:sqrt}
                 c_N=c_N^{\rm coord}=\lceil 2^N/W_N\rceil
                          =\Theta(\sqrt N).
\end{equation}
For the upper bound each source word of type $k$ fills a strip of
relative width $2^{-|2k-N|}$ in a target block of size
$2^N\times 2^N$, by truncating the longer wire. The two orientations
have equal capacity by symmetry. Split the central words evenly
when $N$ is even, since $\binom{2m}m$ is even for $m\ge1$.
With the indicated number of copies each orientation can fill
$2^{N-1}$ whole blocks. Indeed process strips in decreasing order
of width. Each remaining gap in the current block is an integer
multiple of the next dyadic width. Use the word label to specify
the strip offset and discard unused strips. Finally the largest
binomial coefficient is $\Theta(2^N/\sqrt N)$ and the geometric
weights sum to a bounded quantity. This proves \eqref{eq:sqrt}.

\subsection{Merging two pairs}
Merge parties $i^+,j^+$ into one party and $i^-,j^-$ into another.
This is a coarsening of the party structure on both tensors.
The merged coordinate space contains inactive coordinates with
unequal original block labels. After removing unused coordinates
one obtains the normal form with $X_i=X_j$. When $d\ge3$,
Lemma~\ref{lem:recognition} shows that the reduced arrays agree
up to local permutations exactly when $F$ vanishes under this
identification. If the original formats agree, the permutations
extend to the unused coordinates as well. This qualification is
necessary. For example, $P=A+B$ and $Q=2A$ with an additional
idle pair become the same polynomial upon identifying $A,B$,
but the merged local dimensions are $3\cdot3$ and $4\cdot2$.
When $d=2$ the reduced tensor is a matrix, and
\eqref{eq:cuts} already implies equality under the identification.
This merging operation groups the two positive endpoints and the
two negative endpoints separately.

Mark $s\ge2$ pairs. Let $A_1,\ldots,A_s$ be their variables and
write $X$ for the remaining variables. Define
\[
        V_s(A)=\prod_{1\le i<j\le s}(A_i-A_j),\quad
        q_s=s(s-1),\qquad e_s=2(s-1).
\]

\begin{proposition}[Rigidity under comparison]\label{prop:rigid}
Suppose that identifying any two marked variables makes $P$ and $Q$
identical. If $\T(P)$ supplies $\T(Q)$ asymptotically, then
\[
                     F=V_s^2 H,\qquad H\ge0\text{ on }[1,2]^d
\]
for an integer polynomial $H$. Conversely such a factorization is
sufficient. A nonzero ordered difference therefore requires total
degree at least $q_s$ and individual degree at least $e_s$ in each
marked variable. For $s\ge3$ the identification condition alone
implies equal cut spectra.
\end{proposition}
\begin{proof}
Each linear difference divides $F$. Since $F$ is nonnegative on
the cube, the first normal derivative on a collision plane vanishes
in the interior, hence identically on that plane. Each difference
therefore divides twice. The linear factors are pairwise nonassociate
primes in the integer polynomial ring. The quotient is nonnegative
off the collision planes and then everywhere by continuity.
The converse is Theorem~\ref{thm:cost}. In the substitutions of
\eqref{eq:cuts} any three marked variables take at most two values.
\end{proof}

\begin{proposition}[The extra cost of equal cut spectra]\label{prop:low}
If \eqref{eq:cuts} holds and the tensors are comparable, then
either $P=Q$ or the largest individual exponent is at least three
and the largest total degree is at least four. Both lower bounds
are attained with two marked variables by the difference
\begin{equation}\label{eq:gate}
                L(A,B)=(A-B)^2(2-A)(2-B).
\end{equation}
\end{proposition}
\begin{proof}
Reverse the order if needed. If $F\ne0$ is nonnegative on the cube,
its sum over all coordinate permutations is nonzero, is symmetric,
and still satisfies \eqref{eq:cuts}. Translate the common anchor $2$
to zero. Expand the result in symmetric monomial sums. A term of
total degree $j$ and support size $h$ contributes, on a tuple with
$b$ coordinates equal to $T-2$ and the rest zero, a nonzero fixed
multiple of
\[
                            \binom bh(T-2)^j .
\]
These functions of $b,T$ are linearly independent as $(h,j)$ vary.
For individual exponents at most two there is at most one exponent
partition for each $(h,j)$, since $j-h$ is the number of twos.
The same uniqueness holds for total degree at most three. Either
bound forces the symmetrization to vanish, a contradiction.
The polynomial in \eqref{eq:gate} is nonnegative on the cube and
vanishes on $\{2,T\}^2$. Take its positive and negative coefficient
parts as $P,Q$.
\end{proof}

\subsection{How large can the bounded overhead be?}

There is no absolute constant in Theorem~\ref{thm:bounded}, even
for four parties and even if one discards any finite prefix of
powers. For $h\ge1$ set $s=2^h$ and take positive and negative
coefficient parts
\begin{equation}\label{eq:dilated}
        P_h-Q_h=(A^h-B^h)^2(s-A^h)(s-B^h).
\end{equation}
The cut identities hold, the difference is nonnegative on the
cube, and $R=1$.

\begin{proposition}\label{prop:arbitrary}
For all $h,N\ge1$, the exact copy
counts over every field and the complex border counts for this
family satisfy
\[
              c_N\ge \tfrac{1}{100}\min\{\sqrt N,2^{h/4}\}.
\]
\end{proposition}
\begin{proof}
Use the two singleton cuts as in \eqref{eq:sqrt}. Weight each
letter $(a,b)$ of either polynomial by $2^{(a+b)/2}$ and normalize
to a probability. The common normalizer is
$Z=2(s^3+s^{5/2}+s^2)$. If $D=(a-b)/h$ and $S_N$ is the sum of
$N$ independent draws of $D$, the cost in \eqref{eq:mins} equals
$Z^N\mathbb E\,2^{-h|S_N|/2}$. Expanding \eqref{eq:dilated}
gives the symmetric laws below, where
$\theta=\sqrt s/(s+\sqrt s+1)$.
\[
\begin{array}{c|cc}
 &\text{mass }1-\theta&\text{mass }\theta\\ \hline
 P_h & |D|=2 & |D|=1\\
 Q_h & D=0 & |D|=3 .
\end{array}
\]
Write $p_m=2^{-m}\binom{m}{\lfloor m/2\rfloor}$. The recurrence
$p_{2j+2}=p_{2j+1}=p_{2j}(2j+1)/(2j+2)$ gives
$p_m\le1/\sqrt{m+1}$ and $p_{2j}\ge1/\sqrt{4j}$ for $j\ge1$
by induction. Under $P_h$, condition on the magnitudes. At least
$N/2$ coincide. Fixing the remaining signs first gives each atom
of the sum probability at most $\sqrt{2/N}$. Summing the geometric
weights bounds the normalized cost by
$\sqrt{2/N}(3+2\sqrt2)$.

Under $Q_h$ the number $J$ of nonzero draws is binomial with
parameter $\theta<1/2$. Its probability of being even is at least
$1/2$. With probability at least $1/4$ it is even and at most
$4N\theta$, by Markov's inequality. Conditional on such $J$ the
probability of zero sum is $p_J\ge1/\sqrt{1+8N\theta}$, including
$J=0$. Dividing the two cost estimates and using
$\sqrt{1+8N\theta}\le3\max(1,\sqrt{N\theta})$ gives the result,
since $\theta\le 2^{-h/2}$ and $12\sqrt2(3+2\sqrt2)<100$.
\end{proof}

At $h=1$ each array has format $(42,42,42,42)$, fourteen blocks
and 96 nonzero entries. The two costs at $N=1$ are 20 and 28.
The exact minimum copy count is two. In terms of the two wire
dimensions the positive blocks have multiplicities
\[
 4(4,1),\quad4(1,4),\quad2(4,2),\quad2(2,4),
            \quad1(8,2),\quad1(2,8).
\]
Use two copies. Truncate the four blocks with a dimension eight to
two $(8,1)$ and two $(1,8)$. Join the four $(4,2)$ blocks in pairs
along their second wire to make two $(4,4)$. Truncate the four
$(2,4)$ blocks to $(2,2)$. Truncate the eight $(4,1)$ blocks to
$(2,1)$ and join them in pairs to make four more $(2,2)$.
Discard the remaining blocks. This gives exactly $Q_1$. In two
variables, the cut identities and nonnegativity force divisibility by
\eqref{eq:gate}. Either individual degree at most three or total
degree at most four forces the nonzero quotient to be a positive
integer constant. In this sense the example is minimal after
deleting common blocks.

\subsection{Continuous families of measurements}
For a vector of outer demands $r\ge0$, let
\[
       U_P(r)=\sup\{r_0:(r_0,r)\in\Rc(P)\},
       \qquad\sup\varnothing=-\infty .
\]
Suppose that both polynomials are symmetric in the marked variables
and coincide on every marked collision plane. Then
\begin{equation}\label{eq:blind}
    U_P(r)=U_Q(r)\quad\text{whenever any two marked demands agree}.
\end{equation}
Indeed, in \eqref{eq:region} replace the corresponding two charges
by their arithmetic mean. The left-hand side is unchanged and the
right-hand side can only decrease by convexity of the log sum of
exponentials and symmetry. Thus the restricted inequalities determine
the whole slice, including feasibility. Conversely, under the same separate symmetry assumptions, equality
on these demand slices forces agreement on the marked collision
planes. Average the two rates at equal charges in the support formula
of Corollary~\ref{cor:region}, then use the polynomial identity theorem.
In particular, if such a pair is strictly ordered, exchanging the
two inputs leaves every adaptive measurement with at most $s-1$
distinct marked demands unchanged while reversing the decision.
Unmarked demands are unrestricted.
\section{A quartic with small coefficient mass}\label{sec:real}

For a polynomial $f$ let $\norm f_1$ denote the sum of absolute
values of its coefficients. For explicit zero--one arrays an integer
of large magnitude cannot be treated as a cheap multiplicity.
We record a reduction with linear coefficient mass. It produces a
strict inequality from a closed feasibility problem. The small
scale in the reduction is generated by variables.

\begin{lemma}[A minimum bound]\label{lem:minimum}
Let $f\in\Z[y_1,\ldots,y_n]$ have total degree at most four and
$\norm f_1\le L$, $L\ge1$. If its minimum on $[0,1]^n$ is positive,
then it is at least $2^{-B4^n}$, where
\[
      B=2n+2+(3n+5)\lceil\bits(4L)\rceil .
\]
\end{lemma}
\begin{proof}
Minimize $f(y)+(u/5)\sum_i y_i^5$ for a sequence $u>0$ tending
to zero. Along a subsequence the chosen minimizers lie in the
relative interior of the same face. The $f$-values tend to the
original minimum by uniform convergence. Restrict $f$ to this face,
calling the result $g$ in $h$ free variables. We have $\norm g_1\le L$.
At a vertex a positive value is an integer. Otherwise, at each
selected point, with $v=1/u$,
\[
                    y_i^4=-v\,\partial_i g(y),\qquad 1\le i\le h .
\]

Use the $D=4^h$ monomials $y^\alpha$ with individual exponents
below four. In each $g(y)y^\alpha$ replace any fourth power by the
corresponding right-hand side, choosing the least available index.
Each replacement reduces total $y$-degree along that term by at
least one. After at most $3n+4$ replacements along every path only
the designated monomials remain. The rows of their coefficients
form a matrix $M(v)$ over $\Z[v]$, with row coefficient mass
at most $G=L(4L)^{3n+4}$. The evaluation vector of the monomials
contains $1$ and is a right eigenvector of $M(v)$ with eigenvalue
$g(y)$. Only the evaluations at the selected stationary points
are needed. No basis assertion about a quotient ring is required.

The determinant $\det(YI-M(v))$ is nonzero, being monic in $Y$.
Its coefficient mass is at most $D!(1+G)^D\le2^{B4^n}$, by
expanding over permutations and using $D\le4^n$.
Divide by the highest occurring power of $v$ and pass to the
subsequence limit. The coefficient of that power is a nonzero
integer polynomial in $Y$ vanishing at the minimum.
After removing a possible power of $Y$, its constant term has
absolute value at least one. A positive root below one is at least
the reciprocal of the coefficient mass, which proves the claim.
\end{proof}

\begin{proposition}[A sparse strict-inequality reduction]\label{prop:real}
From an instance of \textup{ETR-Inv} of size $m$ one can construct
in polynomial time a polynomial $F$ with integer coefficients in
$O(m)$ variables, with
\[
       \deg F\le4,\qquad \deg_{X_i}F\le2,\qquad
       \norm F_1=O(m).
\]
Every monomial involves at most two distinct variables. The
polynomial is always positive somewhere on $[1,2]^n$. It is
negative somewhere on that cube if and only if the instance is
feasible. Here $n$ denotes the
number of variables of the constructed polynomial. In particular,
nonnegativity on this cube with these bounds is $\ar$-complete.
\end{proposition}
\begin{proof}
We use the $\er$-completeness of \textup{ETR-Inv}
\cite[Theorem 7]{AAM}. Its variables range over $[1/2,2]$ with
constraints $x=1$, $x+y=z$, $xy=1$. If an inversion uses the same
variable twice, replace it by $x=1$. Substitute $x=(1+3y)/2$
with $0\le y\le1$ and clear the constant denominators per equation.
The sum $f$ of squared residuals has degree at most four,
individual degrees at most two, and coefficient mass at most
$L=400(m+1)$, taking $m$ at least the number of variables and
equations. Its zero set on the cube represents the solutions.

Let $n_0$ be the original number of variables. Use the $B$ of
Lemma~\ref{lem:minimum} for $n_0,L$ and set
$\ell=2n_0+\lceil\bits(B+1)\rceil$. Add unit-interval variables
$z_0,\ldots,z_\ell$ and $w_0,\ldots,w_{\ell-1}$. The
following identity keeps each monomial supported on at most two
variables while preserving a contracting recurrence.
\begin{align}
 L(u,z,v)&=(4v-uz)^2+(5-4v)(u-z)^2 \notag\\
          &=16v^2+u^2z^2-4v(u^2+z^2)+5(u-z)^2 .\label{eq:cancel}
\end{align}
Write
\begin{equation}\label{eq:chain}
 G=16\left(f+(z_0-1)^2+
 \sum_{i=0}^{\ell-1} L(w_i,z_i,z_{i+1})\right)-z_\ell^2 .
\end{equation}
On the unit cube $5-4v\ge1$, so the additional penalty controls
$|u-z|^2$. The three-variable term in the first square cancels
exactly. The original squared linear equations also use at most
two variables per monomial, and every nonlinear equation involved
only two variables to begin with.
On an exact chain $a_0=1$, $a_{i+1}=a_i^2/4$, so
$a_i=4^{1-2^i}$. If $f$ vanishes, choose $w_i=z_i=a_i$ and
$z_\ell=a_\ell$, giving $G<0$.

Conversely suppose $G<0$. Write $b=z_\ell>0$. Each unsquared
residual has magnitude below $b/4$. On the unit interval
\[
 \abs{z_{i+1}-a_{i+1}}
   \le\frac{\abs{4z_{i+1}-w_i z_i}}4+
       \frac{\abs{w_i-z_i}}4+\frac{\abs{z_i-a_i}}2 .
\]
Induction gives $\abs{z_i-a_i}<b/4$ and hence $b<4a_\ell/3$.
Consequently
\[
        f<b^2/16<a_\ell^2/9<2^{-B4^{n_0}} .
\]
The last inequality uses $2^\ell\ge4^{n_0}(B+1)$.
Lemma~\ref{lem:minimum} forces a zero of $f$. Setting all the added
variables to zero gives $G>0$ independently of $f$.

Finally substitute $X_i-1$ for each unit-interval variable.
This cannot enlarge monomial supports. The split $w_i,z_i$
in \eqref{eq:chain} keeps individual degrees at most two. The added terms have bounded coefficient mass per link.
Translation multiplies the mass of any degree-four monomial by
at most $16$. The large number $2^{B4^{n_0}}$ is never written
down. Membership follows by existentially witnessing a negative
value, and complementing.
\end{proof}
\section{Sharp transitions in the comparison problem}\label{sec:hardness}

We take as a yes instance an ordered pair of supplies and targets
satisfying the stated structural conditions with the target
asymptotically obtainable from the supply. The results hold for
all the comparisons in Section~\ref{sec:normal}. In particular the
same reduction works simultaneously over all fields.

\begin{theorem}[Equal spectra]\label{thm:eight}
For tensors \eqref{eq:normal} with equal cut spectra, comparison
has the following complexity.
\begin{enumerate}
\item If every individual exponent is at most two, or if the total
degree is at most three, the problem belongs to $\PPt$. Every yes
instance has locally permutation-equivalent tensors.
\item For individual exponents at most three and total degree at
most eight, the problem is $\ar$-complete. Hardness still holds if
two distinguished pairs are interchangeable in both inputs and
merging them makes the inputs locally permutation-equivalent.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:recognition} we can compare the lists of monomials.
Proposition~\ref{prop:low} proves the first assertion. For the second,
all stated structural conditions are polynomial-time checkable by
the preceding sections. By Theorem~\ref{thm:cost}, a certificate
of failure is a point of the cube with $Q>P$. This gives membership
in $\ar$ for the yes language, including the convention on malformed
inputs.

Take the polynomial $F$ of Proposition~\ref{prop:real}. Use two
fresh variables and the signed polynomial
\[
                D(A,B,X)=(A-B)^2(2-A)(2-B)F(X).
\]
Write $D=P-Q$ using positive and negative coefficient parts.
These are nonzero since $D\ne0$ and $D(\one)=0$. The polynomials
are separately invariant under interchanging $A,B$ and agree when
$A=B$. For any substitution of variables by $2$ and $T$, the
prefactor is zero. Thus Lemma~\ref{lem:cuts} applies regardless
of the other variables. The prefactor is nonnegative on the cube
and positive somewhere, so $P\ge Q$ on the cube if and only if
the original instance is infeasible. This is a reduction from the
complement of \textup{ETR-Inv}.

The prefactor has total degree four, individual degrees three and
coefficient mass $28$. Hence the two output lists together
have $O(m)$ letters. Each block uses at most $2^8$ nonzero entries,
each of length $O(m)$ indices, and every index has $O(\log(m+2))$
bits. The reduction writes the arrays in polynomial time. The largest
dimension at a party within a block is at most eight. The original
variables in fact use dimensions at most four.
\end{proof}

For a fixed $s\ge3$ consider the same problem with $s$ marked pairs.
Require that any identification of two marked variables gives
the same polynomial in both inputs. We may additionally impose
permutation symmetry within the marked set. Both conditions are
easy to test, using transpositions for symmetry.

\begin{theorem}[Any fixed number of marked pairs]\label{thm:marked}
Let $s\ge3$ be fixed. Under the identification requirement, all
cut spectra agree. The following conclusions hold with or without
the additional marked symmetry.
\begin{enumerate}
\item Below individual exponent $e_s=2(s-1)$, all comparable inputs
are locally permutation-equivalent, and comparison is in $\PPt$.
\item At exponent bound $e_s$, comparison is $\ar$-complete already
for total degree at most $q_s+4=s(s-1)+4$.
\item With the same exponent bound and total degree at most
$q_s+1$, comparison is in $\PPt$. At total degree at most $q_s+2$
it is $\coNP$-complete.
\end{enumerate}
\end{theorem}
\begin{proof}
The first part is Proposition~\ref{prop:rigid}. For the second,
replace the prefactor in Theorem~\ref{thm:eight} by $V_s(A)^2$.
Its integer coefficient mass depends only on $s$. It is positive
at distinct marked coordinates and vanishes on every collision plane.
Its individual degree in each marked variable is $2(s-1)$.
The unmarked variables have individual degrees at most two.
All size and sign arguments therefore carry over.

For the upper bounds in the third part test divisibility by
$V_s^2$ and reject if it fails. Polynomial division here has
polynomial cost since $s$ and the total degree bound are fixed.
The zero polynomial is accepted. Otherwise we are left with
nonnegativity on a box of a polynomial of degree at most one
or at most two, respectively. An affine polynomial is minimized
by choosing each coordinate endpoint according to the sign of
its coefficient. A quadratic with a negative minimum has a rational
negative witness of polynomial bit length. Indeed choose the face
whose relative interior contains a minimizer. The stationarity
conditions on that face are linear. Intersect these equations with
the closed face. The quadratic is constant on this polytope, since
its directional derivative vanishes on every segment therein.
A vertex has polynomial bit length by Cramer's rule, also when
the stationary equations are singular.

For the matching lower bound let $G$ be a loopless undirected graph and
let $k$ be an integer. Write
\[
     C_G(z)=\sum_{ij\in E(G)}(z_i+z_j-2z_i z_j).
\]
It is affine in each coordinate. Its maximum on $[0,1]^n$ is
attained at a vertex and equals the maximum cut size.
Use the two coefficient parts of
\begin{equation}\label{eq:cutreduce}
                 V_s(A)^2\big(k-C_G(X-\one)\big).
\end{equation}
For a graph with an edge and $0\le k\le |E(G)|$, this is a
nonzero polynomial of coefficient mass $O_s(|E(G)|)$ satisfying
the required identities. Comparison holds precisely when the
maximum cut is at most $k$. This gives $\coNP$-hardness.
\end{proof}

The reduction with symmetry has a direct operational consequence.
By \eqref{eq:blind}, even complete knowledge of the common boundary
on every slice where two marked demands coincide does not determine
the direction of conversion. For example, exchange the inputs in
any strictly ordered pair from the construction. Every such boundary
answer and every cut spectrum remains unchanged, but the answer to
the decision problem changes.

\subsection{How many nontrivial wires must a block contain?}
A different sparsity parameter counts the pairs of dimension greater
than one in a single block. Equivalently, count the variables of
positive exponent in a monomial, without multiplicity. We call
this its support size.

\begin{theorem}[Adjacent support sizes]\label{thm:adjacent}
Fix $s\ge2$ designated pairs. Require individual exponents at most
two outside them. Use the following bounds on the designated pairs.
\begin{enumerate}
\item For $s=2$ allow exponents at most three and require equal cut
spectra. No merger or exchange symmetry is required.
\item For $s\ge3$ allow exponents at most $2(s-1)$ and require equality
under every identification of two designated variables.
\end{enumerate}
In both cases comparison is in $\PPt$ at support size at most
$s+1$. It is $\ar$-complete at support size at most $s+2$. The hard
instances have total degree at most $8$ for $s=2$ and $s(s-1)+4$
otherwise. They are symmetric on the designated set.
\end{theorem}

\begin{proof}
For $s\ge3$ the factor $V_s^2$ in Proposition~\ref{prop:rigid}
exhausts the degree in each marked variable. The quotient depends
only on the remaining variables. The coefficient of
$\prod_{i=1}^s A_i^{s-1}$ in $V_s^2$ is
$(-1)^{\binom s2}s!$. Indeed the exponents in the two determinant
terms must be complementary permutations.

For $s=2$ write the designated variables as $A,B$. Suppose
$D=P-Q$ is nonnegative. Fix $1<T<2$ and $A,B\in\{2,T\}$.
Initially $D=0$ whenever all the remaining variables also lie in
$\{2,T\}$ by \eqref{eq:cuts}. Free the remaining variables one at
a time. After fixing all previously freed coordinates arbitrarily,
the next univariate polynomial has a zero at $2$ and a double zero
at the interior point $T$, by nonnegativity. It has degree at most
two and so vanishes identically. This proves the induction.
It follows that the restrictions at $(2,T),(T,2),(T,T)$ vanish
for all unmarked coordinates. The diagonal factor is double by
nonnegativity in the interior. Hence
\[
               D=(2-A)(2-B)(A-B)^2 H(X),
\]
where the marked degrees are again exhausted. The coefficient of
$A^2B^2$ in the prefactor is $-2$.

In either case extract the putative $H$ from the displayed
full-support coefficient and check the product identity exactly.
Reject if it fails. At support size at most $s+1$, every monomial
of $H$ contains at most one variable. Thus $H$ is a constant plus
separate univariate quadratics. Its minimum on the box is found
by rational comparisons at endpoints and stationary points.
Nonnegativity of the prefactor and strict positivity on an open
dense subset prove the equivalence with the minimum test.

For hardness, each monomial of the polynomial in
Proposition~\ref{prop:real} uses at most two variables by
\eqref{eq:cancel}. Multiplication by the prescribed prefactor uses
at most $s$ additional variables. The earlier reductions therefore
have exactly the required bounds. With these fixed exponent and
support bounds, total degree is bounded and all input checks are
polynomial-time.
\end{proof}

In particular, when at most two specified pairs can use dimension
eight and all others use dimensions at most four, the transition
is between three and four nontrivial pairs per block. If the two
pairs are unspecified, they can be found by scanning for exponents
above two. With fewer than two such pairs the same proof applies
after adding arbitrary designations.

\begin{corollary}
For the two-designation model of Theorem~\ref{thm:adjacent},
comparison is in $\PPt$ at total degree at most five and is
$\coNP$-complete at total degree at most six.
\end{corollary}
\begin{proof}
After division by \eqref{eq:gate}, the remaining degrees are at
most one and two. Apply the tests from Theorem~\ref{thm:marked}.
For hardness replace $V_s^2$ in \eqref{eq:cutreduce} by $L$.
\end{proof}
\subsection{Hardness with bounded multiplicities and planar interactions}
\label{sec:planar}

We give a strengthening that controls the occurrence pattern of
the unmarked pairs. For a polynomial its interaction graph has one
vertex per variable, adjacent if some monomial contains both. For a
pair of polynomials take the union. In the tensor language this
records whether two pairs have nontrivial wires in a common block.
For comparison with real-algebraic normal forms, Ganz
\cite[Theorem 8.1]{Ganz} obtains a planar subcubic graph and three
variables per monomial for arbitrary fixed alternating prefixes.
Here we need two variables per monomial for a single existential
block. We give the details because the difference of one variable
affects Theorem~\ref{thm:adjacent}.

\begin{proposition}\label{prop:planar}
The sign reduction of Proposition~\ref{prop:real} can keep its degree
and monomial support bounds, with a planar interaction graph of
maximum degree three and every coefficient of absolute value at most
$4096$, including the constant term. In this version the two linear
size bounds are replaced by $N=O(m^2)$ output variables and
coefficient mass $O(N)$. Consequently the hard instances of
Theorem~\ref{thm:adjacent} can be required to have a planar
subcubic interaction graph after deleting the $s$ marked pairs.
Every exponent vector then has multiplicity bounded by a constant
depending only on $s$.
\end{proposition}

\begin{proof}
We use a separate reduction, with every variable in $[1,2]$ from
the outset. Substitute $x=(3X-2)/2$ in \textup{ETR-Inv}.
For each required constant one introduce fresh $H,J$ with
$J=2H$, forcing $H=1$. Use the equations
\[
\begin{array}{c|l}
x=1 & 3X=4H\\
x+y=z & 2M=X+Y,\quad M=M',\quad 6M'=3Z+2H\\
xy=1 & 3XY-2X-2Y=0 .
\end{array}
\]
Again simplify a self-inverse variable first. The new averages stay
in the allowed interval. Each residual has zero constant coefficient.

Arrange one terminal per occurrence. Connect equal copies by
equality paths, permuting the order of the terminals by a sequence
of at most quadratically many adjacent swaps. At a crossing with
cyclic boundary order $a,b,a',b'$ use a centre $p$ and
\[
                    2p=a+b,\quad 2p=a'+b,\quad 2p=a+b'.
\]
The equations transmit $a=a'$ and $b=b'$ exactly. They extend any
inputs by their average. Each equation fits in one of the three
successive sectors of the disc. This is the average crossing of
\cite[Lemma 8.3, equation (5)]{Ganz}, related to the sum
construction in \cite{DKMR}. In a small disc around each variable, copy its
value to separate occurrence leaves using a binary tree of equality
edges respecting the cyclic terminal order. This can also be done
at a crossing centre. Now replace each linear equation of arity
three by a triangle on its three leaves, each binary constraint
by an edge. This is planar, with degree at most three since a leaf
has only one incident copying edge. Within each original constraint
box the addition gadget consists of two triangles connected by an
edge and a leaf for the pin. Its three input terminals can be placed
in their specified order by reflecting the drawing. Repeated input
occurrences use separate leaves. Only endpoints and actual
crossings need a subdivision, so the number of new variables and
equations is $O(m^2)$.

Let $f_*$ be the sum of squares of all resulting residuals, including
all equalities. Each monomial uses at most two distinct variables.
A linear equation contributes only quadratic terms and the only
nonlinear equation is binary. For the minimum bound alone translate
$X=1+y$. Each residual then has coefficient mass at most $12$, so
take $L=144(m_*+1)$ for $m_*$ equations. Choose $\ell$ as in
Proposition~\ref{prop:real} with the new number of variables.
The output polynomial retains the original $[1,2]$ coordinates.

For the small scale use additional variables $Z_i,U_i,W_i$ in
$[1,2]$ and write $z_i=2-Z_i$, $u_i=2-U_i$, $w_i=2-W_i$. Define
\begin{align*}
 B_i&=(2z_{i+1}-u_iw_i)^2+(3-2z_{i+1})(u_i-w_i)^2,\\
 E_*&=(Z_0-1)^2+\sum_{i<\ell}((W_i-Z_i)^2+B_i),\\
 F_*&=32(f_*+E_*)-(2-Z_\ell)^2 .
\end{align*}
In $B_i$ the mixed three-variable terms cancel as in
\eqref{eq:cancel}. Each link contributes only the triangle
$U_i,W_i,Z_{i+1}$ and the edge $Z_iW_i$, so planarity and the
degree bound persist.

For $\rho=\sqrt{E_*}$, $a_i=2^{1-2^i}$ and $e_i=|z_i-a_i|$,
we have $e_0\le\rho$, and the three deviations in a link are at
most $\rho$ since $3-2z_{i+1}\ge1$. Hence
\[
 e_{i+1}\le (1+a_i)(\rho+e_i/2).
\]
Indeed $|u_iw_i-a_i^2|\le |w_i-a_i|+a_i|u_i-a_i|$.
It follows that $e_1\le3\rho$, $e_2\le4\rho$ and
$e_i\le4\rho$ thereafter. On writing $\mu_*=\min f_*$ we obtain
\[
     32\mu_*-2a_\ell^2\le\min F_*\le32\mu_*-a_\ell^2 ,
\]
where the lower estimate follows by completing the square in
$32\rho^2-(a_\ell+4\rho)^2$ and the upper by the exact chain.
The minimum bound proves the required sign distinction.
The polynomial is positive at some point, for instance with
$Z_0=2$ and $Z_\ell=2$.

Finally, in the original variables the first residual of $B_i$ is
$2U_i+2W_i-2Z_{i+1}-U_iW_i$, with no constant. The second term
is $(2Z_{i+1}-1)(U_i-W_i)^2$. Thus $\norm{B_i}_1\le49+12=61$.
The constant coefficient of $F_*$ is $28$. In $f_*$ a squared
residual has individual coefficient magnitudes at most $36$ and
a variable occurs in at most three equations. Each link variable
belongs to at most one triangle and one other square. The remaining
coefficient magnitudes are bounded by
$32\max\{3\cdot36,61+4\}+9<4096$. The support and degree bounds
give linear monomial count. Multiplication by the separate marked
factor preserves the unmarked interaction graph and multiplies the
coefficient bound by at most its largest coefficient magnitude.
\end{proof}
\section{The size of a separation}\label{sec:quant}

A reduction from a strict real inequality need not preserve an
inverse-polynomial gap. For real polynomials, compare the precision
and additive gap results in \cite{Ganz}. Our gap is for the logarithm
of a quotient, where an additive constant alone may be absorbed by
the size of the positive part. We give both a hardness result with a
constant gap and a family where separating charge vectors require
exponentially many bits in ordinary rational notation.

For fixed $s\ge2$ write $W=L$ of \eqref{eq:gate} when $s=2$ and
$W=V_s^2$ otherwise. Set $j_2=4$ and $j_s=q_s$ for $s\ge3$.
Fix once and for all a rational tuple $A_*$ of distinct interior
marked coordinates and let $w_*=W(A_*)>0$.

\begin{theorem}[Constant gap]\label{thm:gap}
For each fixed $s\ge2$ there is a constant $\epsilon_s>0$ for which
it is $\NP$-hard to distinguish a copy exponent at least
$\epsilon_s$ from zero. The exponent is the common one in
Theorem~\ref{thm:cost}. The reduction has equal cut spectra, the
marked symmetries and identifications, total degree at most $j_s+2$
and at most $s+2$ nontrivial pairs per block. In the zero case the
reverse exponent is positive. In the positive case both exponents
are positive.
\end{theorem}
\begin{proof}
Use the hardness of distinguishing a satisfiable exact three-literal
CNF formula with $m$ clauses from one in which at most $15m/16$
clauses can be satisfied \cite[Theorem 6.5]{Hastad}. We give the
gap transfer to a quadratic explicitly.

Introduce a common Boolean variable $f$ for false. A clause
$(a\lor b\lor c)$ is represented by two not-all-equal clauses
\[
           \operatorname{NAE}(a,b,h),\qquad
           \operatorname{NAE}(\neg h,c,f)
\]
with fresh $h$. Complement all values if needed to make $f$ false.
The maximum number of these two clauses satisfied is two for a
satisfied original clause and one otherwise. This follows by trying
the two choices of $h$.

Create a vertex for each literal and its complement. Each
not-all-equal clause contributes the triangle on its literals,
with edge multiplicities. A triangle contributes two cut edges
when the clause is satisfied and zero otherwise. For a variable with
$t$ occurrences of either sign in the new formula add $2t+1$ edges
between its two signs. Every maximum cut separates them,
since moving one sign if they agree gains $2t+1$ and loses at
most $2t$.
Ignore unused variables and loops. If $B$ is the sum of the added
multiplicities, then $B\le18m$. The maximum cut in the two cases
is $B+4m$ and at most $B+4m-m/8$, respectively.

Use the positive and negative parts $P,Q$ of
\[
       W(A)\big(16(B+4m)-m-16C_G(X-\one)\big).
\]
For the second case the bracket is nonnegative on the whole cube
by multi-affinity. In the satisfiable case it is $-m$ at a maximum
cut. In both cases it is positive at $X=\one$. All structural
conditions follow as before. There are at most $24m$ edges counted
with multiplicity. The translated contribution per edge has
coefficient mass at most $12$. Hence the bracket has mass at most
$5000m$. On the entire box $P$ is at most
$K_s m$ with $K_s=5000\|W\|_1\,2^{j_s+2}$.
In the satisfiable case $Q-P=m w_*$ at the indicated cut with
$A=A_*$. Take $\epsilon_s=\bits(1+w_*/K_s)$.
The reverse assertions follow from positivity at $X=\one$.
\end{proof}

\begin{proposition}[Small positive exponents]\label{prop:tiny}
With the structural restrictions of Theorem~\ref{thm:adjacent},
there are instances indexed by $\ell$ with $O_s(\ell)$ parties and
$O_s(\ell)$ nonzero entries, both exponents positive, and
\[
     c_s a_\ell^2/\ell \ \le\ \rho(\T(P),\T(Q))
                     \ \le\ C_s a_\ell^2,\qquad
                   a_\ell=4^{1-2^\ell},
\]
for positive constants $c_s,C_s$. Every rational separator
$Q(X)>P(X)$ in the box has a coordinate whose denominator has
$\Omega(2^\ell)$ bits. This is also true for rational charges
$x$ with $X=2^x$.
\end{proposition}
\begin{proof}
Take \eqref{eq:chain} with $f=0$ and arbitrary $\ell\ge1$. Translate
all unit-interval variables by one, multiply by $W$, and split the
coefficients as in Theorem~\ref{thm:eight}. Along the exact chain
$Q-P=w_*a_\ell^2$ at $A_*$, with $P=O_s(\ell)$ by the degree
and mass bounds. Conversely a strict separation forces
$0<z_\ell<4a_\ell/3$ in the unit-interval coordinate, while the
bracket in \eqref{eq:chain} is bounded below by $-z_\ell^2$.
Since $P\ge1$, the displayed estimates follow by taking logarithms.
The bracket is positive at the all-zero unit tuple.
A positive rational less than $4a_\ell/3$ needs denominator greater
than $3/(4a_\ell)$. The translated coordinate $1+z_\ell$ has the
same reduced denominator, and its charge is at most
$z_\ell/\ln2$. This proves both precision statements.
\end{proof}

The last assertion concerns explicit rational points in the
separating box. A short straight-line description of the chain
exists, so the result does not lower bound arbitrary certificates.
\section{Which wire graphs admit independent edge charges?}\label{sec:graph}

We now change the fixed architecture. Let $G=(V,E)$ be a finite simple
graph, including its isolated vertices, with at least two vertices
and a nonempty edge set. For an edge $ij$ abbreviate
$\D_{\{i,j\}}(r)$ by $E_{ij}(r)$. Write
\[
   \T_G(P)=\bigoplus_b\prod_{ij\in E} E_{ij}(2^{a_{ij}(b)}),
   \qquad P=\sum_b X^{a(b)} .
\]
All vertices read the sum, including isolated vertices. Say that
$G$ admits independent charges for a comparison if
\begin{equation}\label{eq:graphbox}
 \T_G(Q)\pre\T_G(P)\quad\Longleftrightarrow\quad
 P\ge Q\ \text{on }[1,2]^E
\end{equation}
for all nonzero input polynomials with nonnegative integer coefficients.
The preceding sections use a disconnected matching.

\begin{theorem}[Classification of independent charges]\label{thm:forest}
Fix a field $\K$.
\begin{enumerate}
\item For each of exact asymptotic restriction over $\K$, complex
border comparison and two-error modular comparison, $G$ admits
independent charges if and only if it is disconnected and each
component is a star or a singleton.
\item For each of coordinate and nonnegative exact asymptotic
restriction, $G$ admits independent charges if and only if it is a
disconnected forest.
\end{enumerate}
In each valid case the corresponding finite-copy bounds of
Theorem~\ref{thm:cost} hold, and the upper bound of
Theorem~\ref{thm:uniform} applies under its affine hypothesis.
For each graph failing the first condition there is a single
counterexample valid simultaneously over all fields and for
the border and modular comparisons.
\end{theorem}

The coordinate constructions work on every graph. Each global
index can be split into prescribed edge indices by deleting
readers. For the converse on a disconnected star forest, choose
two centres in different components and place them at opposite
endpoints of the unit interval, treating a singleton as its
own centre. Place every other centre at zero. Each leaf can
be put at its prescribed distance from its centre. The span
is one, so \eqref{eq:typeidentity} and the laminar converse
apply with at most $|V|-1$ positive gaps. In the modular proof
choose $c>2+(|V|-1)\bits D$ before bounding the denominators.

If $G$ is connected, a spanning tree of binary wires supplies a
global binary index by enforcing equality at each vertex. Thus
$\prod_{e\in T}X_e$ supplies the constant polynomial $2$ even
though the box test fails at $\one$. If $G$ contains a cycle,
all but one edge of the cycle supply that edge by enforcing
equality at the intermediate vertices of the complementary path.
The test fails when the omitted variable is two and the others one.
Both counterexamples use integer coordinate maps.

\paragraph{The nonnegative converse.}
Let $G$ be a disconnected forest. Expand the $K$ direct copies
of the source power into word blocks. Under nonnegative maps every
nonzero block image is supported on the target. It factors over
the components of $G$, so its support is a Cartesian product over
at least two components. The target requires the same word at all
vertices. Therefore each such image lies in just one target word.

Fix one target word with dimensions $D_e$. A source word assigned
to it has dimensions $A_e$. There is a cut crossing only edge $e$
since it is a bridge. Across this cut the image has rank at most
$A_e$. Its support is block diagonal in the value on $e$, which is
read on both sides. Thus at most $\min(A_e,D_e)$ such values occur.
Each output tuple is determined by its edge values, so coverage
requires
\[
         \prod_e D_e\le\sum_{A\to D}\prod_e\min(A_e,D_e).
\]
Multiply by $\prod_e D_e^{x_e-1}$, use
$\min(A,D)D^{x-1}\le A^x$ for $0\le x\le1$, and sum over
target words. We get $Q(2^x)^N\le K P(2^x)^N$, as desired.

\paragraph{The three-edge obstruction.}
Every remaining obstruction contains a three-edge path $a,b,c,d$
on distinct vertices. Indeed every nonstar tree has diameter at least three. We will prove that, writing $X,Y,Z$
for the consecutive variables on this path, the two polynomials
\begin{equation}\label{eq:path}
       P=2^{280}(13+4Y^2)-1,\qquad
       Q=2^{280}(X+12Y+Z)
\end{equation}
satisfy $\T_G(Q)\pre\T_G(P)$ over every field, in complex
border comparison and in the modular order.
Yet $P-Q=-1$ at $(2,3/2,2)$. For the path with an isolated vertex
the nonnegative lower bound is therefore
\[
 c_N^{\rm nn}\ge
       \left(\frac{22\cdot2^{280}}{22\cdot2^{280}-1}\right)^N .
\]
The ordinary linear cost has exponent zero on every field.

For a fixed field the qualitative obstruction already follows
from Zhou's boundary theorem \cite[Theorem 4.3]{Zhou} and spectral
duality. With both end charges one, all sites lie on a unit
segment, and the middle charge must be zero or one. Compactness
then separates the forbidden interior value. We give explicit
constants and a proof using the same integer identities for all
fields and for the modular order. The proof uses a replacement
argument related to the potential method in
\cite[Proposition 9.3]{Euclid} and the exterior-algebra
calculation of \cite[Section 3.2]{Euclid}.

\subsection{A finite list of resources}
Let $T_1,\ldots,T_p$ be finite integral tensors on the same parties,
each with an entry one. Include the global binary index. Write
$T^a=\prod_iT_i^{a_i}$. All exponent vectors $a,b_j,x,y$ below
belong to $\N^p$.
Call $d\in\R_{\ge0}^p$ admissible if every identity of the form
\begin{equation}\label{eq:tables}
       T^a=\sum_j L_j(T^{b_j}), \qquad
       L_j\ \text{a product of integer local maps},
       \quad\text{satisfies}\quad
       2^{d\cdot a}\le\sum_j 2^{d\cdot b_j}.
\end{equation}
The list of tensors is finite. The identities in the definition
are unrestricted finite sums. The test below concerns the
particular resources in the list. It does not assume that
arbitrary partial price assignments extend to spectral points.

\begin{lemma}[Comparison on a finite resource list]\label{lem:table}
There are integer maps producing $T^{Nx}$ from $2^{o(N)}$ direct
copies of $T^{Ny}$ if and only if $d\cdot x\le d\cdot y$ for
every admissible $d$ assigning price one to the global binary index.
For each fixed $\epsilon>0$, the maps for all sufficiently large
$N$ can use at most $2^{\epsilon N}$ copies and entries of magnitude
at most $2^{O_\epsilon(N)}$.
\end{lemma}
\begin{proof}
Necessity follows by applying \eqref{eq:tables} to the exact images
in the definition. Write $W$ for the global price. The two-term simple expansion
of the global binary index gives $0\le W\le1$.
Any resource is a single local image of a large global index,
by expansion into integral simple tensors and padding their count
to a power of two. Thus $W=0$ forces every price to vanish. If $W>0$, $d/W$ is admissible. Indeed take the $N$-th
power of an identity and group its words by multiplicities $n_j$.
Within a type the supplies differ by local permutations. A global
index of multinomial size realizes the sum of all the corresponding
maps. Round that size up to a power of two, paying at most one
additional global bit. Thus
\[
  2^{Nd\cdot a}\le
 2^W\sum_{(n_j)}\left[\binom N{(n_j)}
        2^{\sum_j n_j d\cdot b_j/W}\right]^W .
\]
The number of types is polynomial in $N$. Bound every bracket by
the full multinomial expansion and take $NW$-th roots to get the
claim. It remains to prove sufficiency using all admissible prices.

Fix $\epsilon>0$ and an integer $C\ge1$ bounding the base-two
logarithms of simple expansion lengths of the resources. All
admissible coordinates are at most $C$. For an inadmissible $d$
in this box choose a violated identity. Assign probabilities
$\pi_j$ proportional to $2^{d\cdot b_j}$ and put $g_j=b_j-a$,
$c_j=-\bits\pi_j$. Every branch has $d\cdot g_j+c_j<0$.
At admissible $d$ use a bookkeeping step with single branch
$g=x-y$ and $c=-\epsilon/2$. Compactness selects finitely many
tables (including the chosen probabilities) and a common
$\sigma>0$ such that at every point of the box some table has
$d\cdot g+c\le-\sigma$ in all branches.

Choose an integer vector $H$ dominating every ordinary left-hand
exponent. At length $N$ start with $q=0$, $m=0$. The remaining
task is to manufacture $T^{H+q+(N-m)x}$ from copies of
$T^{(N-m)y}$. Use $\eta=1/\lceil\sqrt N\rceil$,
$d_i=\min(C,\eta q_i)$, choose a table valid there and update
$q$ to $(q+g)_+$ in each branch. An ordinary step deducts $a$
from $H+q$ and requests $b_j$ instead. Truncating the update at
zero adds only dispensable factors. A bookkeeping step increments
$m$: one copy of $T^y$ per copy of the child's supply is reserved
since $y+(q+x-y)_+\ge q+x$. Each unused factor can be discarded by local coordinate
functionals selecting its entry one.

Let $\Psi(q)=\sum_i\int_0^{q_i}\min(C,\eta t)\,\mathrm dt$.
Extending the derivative by zero on negative inputs gives
$\Delta\Psi\le d\cdot g+\eta\|g\|^2/2$. Increments are bounded,
so for large $N$ after $l$ steps with ordinary costs summing to $P$,
\[
   \Psi+P\le m\epsilon/2-l\sigma/2,\qquad
   C\sum_i q_i\le\Psi+pC^2/(2\eta).
\]
The first bound forces termination at $m=N$. Expanding the remaining
factors at a leaf costs at most
$2^{N\epsilon/2+O(\sqrt N)}2^{-P}$ copies including the reserve.
The leaf weights $2^{-P}$ sum to one. Combine the copies and discard
the initial reserve. All maps are integral. For fixed $\epsilon$,
the finite table has bounded maximum absolute row sums at each
party. Permutations and tensoring with identities preserve this
bound, and composition is submultiplicative. A branch has
$O_\epsilon(N)$ steps. At a leaf the simple expansions of
$O_\epsilon(N)$ factors have row sums at most $2^{O_\epsilon(N)}$.
Concatenation over direct copies preserves the asserted entry bound.
This proves sufficiency. The finite subfamily selected by compactness
can depend on $\epsilon$.
\end{proof}

Include in the list all binary wires, the global index and the
two tensors under comparison. A normalized admissible price assigns
each wire a number $d_{ij}\in[0,1]$. These numbers form a
pseudometric, by contraction at the middle vertex of a path.
Arbitrary wire dimensions $r$ may be priced as $d_{ij}\bits r$
in identities. To see this, take powers of a fixed identity
and first group the dimensions on each pair in each term. Round
the left side down and the right sides up to binary powers,
then take roots. The rounding cost is bounded independently of
the power on each term. The same argument applies to global indices.
For a global sum of wire products its price is exactly
$\bits P((2^{d_{ij}})_{ij\in E})$. The upper bound follows by
ordinary addition of the embedded blocks in \eqref{eq:tables}.
The lower bound follows by projection to the best multinomial
type with its global index and taking logarithmic limits.

The integer maps of Lemma~\ref{lem:table} can be reduced to any
field. They satisfy the modular definition directly with both
errors zero.

\subsection{Two inequalities on four parties}
We use the small Coppersmith--Winograd tensor \cite{CW} and the
exterior-algebra identity underlying the interpolation method of
\cite{Euclid}. The following finite forms are enough.

\begin{lemma}\label{lem:cw}
For a normalized admissible price and any distinct $a,b,c$,
\[
 d_{ac}+d_{bc}
 \le d_{ab}+2q(1-d_{ab})+4/\ln q\qquad(q\ge2\text{ integral}).
\]
\end{lemma}
\begin{proof}
In coordinates numbered from zero write
$W_q=\sum_{i=1}^q(x_0y_i z_i+x_i y_0 z_i+x_i y_i z_0)$, where
juxtaposition within a term denotes an elementary tensor on $a,b,c$.
The polynomial tensor
\[
 t\sum_{i=1}^q(x_0+t x_i)(y_0+t y_i)(z_0+t z_i)
 -(x_0+t^2\textstyle\sum_i x_i)
  (y_0+t^2\textstyle\sum_i y_i)
  (z_0+t^2\textstyle\sum_i z_i)
 +(1-qt)x_0y_0z_0
\]
has leading term $t^3W_q$ over every field and is a sum of $q+2$
simple terms. Extracting its lowest coefficient after taking powers
costs polynomially many global copies for fixed $q$. Indeed enumerate
tuples of local degrees with the prescribed sum and use the local
coefficient matrices. This uses no field-size assumption.

In $2q$ copies of $W_q$ keep words at $a$ with exactly one zero
in the first half and none in the second, and at $b$ exactly one
zero in the second half and none in the first. At $c$ keep the
words whose only two nonzero positions are $i$ and $i+q$ for some
$i$. Since every letter has exactly one zero, the two exceptional
positions are forced to use the same $i$. All three parties know
$i$. Sorting gives the shared index of size $q$, one $ac$ wire,
one $bc$ wire and $2q-2$ wires on $ab$, all of width $q$. Keep
the shared index only on $ab$. Apply \eqref{eq:tables} after
taking powers of this construction, with the global index paying
for the $q+2$ simple terms at each position. This gives
\[
       (2q-1)d_{ab}+d_{ac}+d_{bc}\le 2q\ln(q+2)/\ln q .
\]
Use $\ln(1+2/q)\le2/q$.
\end{proof}

\begin{lemma}\label{lem:exterior}
Write $\alpha=d_{ab},\beta=d_{bc},\gamma=d_{cd}$,
$u=d_{ac},v=d_{ad},w=d_{bd}$. Then
\begin{equation}\label{eq:exterior}
        6^\alpha4^\gamma\le
            6^u4^{\beta+w}+4^{u+v}6^\beta .
\end{equation}
\end{lemma}
\begin{proof}
On $\bigwedge^2\Z^4$ write $L_i$ for exterior multiplication by
the $i$-th basis vector and $\partial_j$ for contraction with the
$j$-th dual basis vector, using adjacent layers as needed. The
identity
\[
        \partial_j L_i+ L_i\partial_j=\mathbf1_{i=j}I
\]
holds also in characteristic two. The matrix entries, with input
at $a$, output at $b$ and $i,j$ at $c,d$, give a decomposition
of $E_{ab}(6)E_{cd}(4)$. The first term uses
$E_{ac}(6)E_{cb}(4)E_{bd}(4)$, since the intervening layer is
$\bigwedge^3\Z^4$. The second uses
$E_{ad}(4)E_{ac}(4)E_{cb}(6)$ through $\bigwedge^1\Z^4$.
Apply \eqref{eq:tables}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:forest}]
Suppose the evaluated difference in \eqref{eq:path} were negative.
Then
\[
        (2-2^\alpha)+(2-2^\gamma)+(2\cdot2^\beta-3)^2<2^{-280}.
\]
In particular $\alpha,\gamma>1-2^{-279}$ and $0.57<\beta<0.60$.
Use Lemma~\ref{lem:cw} with $q=2^{256}$ on $ab$ and $cd$.
Since $2q\,2^{-279}+4/\ln q<0.024$, we have
\[
       u+\beta<1.024,\qquad \beta+w<1.024,\qquad u+v<1.024 .
\]
The triangle inequality gives $u\ge\alpha-\beta>0.399$.
Hence $w<0.46$, $v<0.63$ and $u+\beta-\alpha<0.03$.
After dividing \eqref{eq:exterior} by $6^\alpha$, its right-hand
side is bounded by
\[
 6^{0.03}\big((2/3)^{0.57}4^{0.46}
                +(2/3)^{0.39}4^{0.63}\big)
      <1.06(0.80\cdot1.9+0.86\cdot2.4)<3.9,
\]
while $4^\gamma>4^{0.99}>3.9$. All decimal comparisons here
can be checked by taking positive integer powers. This contradiction
proves the price inequality for every normalized admissible price.
Apply Lemma~\ref{lem:table} to the integral identities above.
The same maps work in every field and have the required height
for the modular order. Exact complex images are also border images.
\end{proof}

Notice that the argument uses the middle edge only through its
charge. The corner $(1,\beta,1)$ with $0<\beta<1$ cannot occur
for normalized prices on this path. Indeed Lemma~\ref{lem:cw}
with $q\to\infty$ would give $u=w=1-\beta$, $v=\beta$.
In the exterior proof replace $4$ by an even $M$ and the middle
layer by $\bigwedge^{M/2}\Z^M$. Both adjacent layers are smaller.
Cancelling the middle dimension gives
$M\le M^\beta+M^{1-\beta}$, impossible for large $M$.
\section{Scope and questions}\label{sec:scope}
The complexity classification concerns the sparse, variable-order
normal form in \eqref{eq:normal}. It gives hardness for sparse tensor
comparison in general but no upper bound for arbitrary tensors.
Nor does it give hardness for dense input, bounded ambient local
dimension, or a fixed number of parties. For fixed $d$ the polynomial
box problem has fixed real dimension. The exponent bounds here
apply \emph{inside each block}.

The two quantitative constructions serve different purposes.
The constant-gap reduction need not have planar interactions.
The small-gap family uses $O_s(\ell^2\log(\ell+2))$ bits in the
full tuple encoding, so the precision lower bound is stated as a
function of the party count.

Theorem~\ref{thm:bounded} leaves a finite question. For a given
nontrivial comparable pair with equal spectra, what is the least
integer bounding all $c_N$? Do the weighted inequalities
\eqref{eq:mins} together with an integer packing of block supports
determine this bound? Even the asymptotic oscillation of $c_N$
between its finite possible values remains to be understood.

The adjacent support-size result keeps unmarked exponents at most
two. Removing that condition can lead to a sign test on a sum of
univariate algebraic minima, to which the quadratic algorithm does
not apply.

\paragraph{Computational checks.}
The supplementary programs verify explicit coordinate maps and cut
histograms for the example in \eqref{eq:dilated}, finite versions of
the cost tests and strip allocation, the two-variable cancellation
and gap gadgets, and the tensor identities for the path obstruction.
The arguments for arbitrary powers and the complexity results
do not depend on these computations.

\paragraph{Disclosure on AI use.}
OpenAI Codex assisted substantially with developing the mathematical
arguments, searching for prior results, drafting the manuscript,
writing verification programs and testing examples. The accompanying
programs check finite identities and reductions. They do not
constitute a formal verification of the theorems. The author
assumes responsibility for all content.

\end{document}